%% file: main.tex
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[letterpaper,10pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{tikz,float}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {-2.5ex plus -0.6ex minus -0.2ex}%
  {0.8ex plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\AtBeginDocument{\setlength{\parskip}{5pt plus 1pt minus 0.5pt}}
\AtBeginDocument{\hypersetup{pdftitle={Quantum Representative Kernelization: A Framework for Parameterized Quantum Query Algorithms}}}
\usetikzlibrary{arrows.meta,fit,backgrounds}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\newcommand{\AuthorName}{A.A.Foda}
\newcommand{\AuthorEmail}{egretta.thula.1975@gmail.com}
\author{\AuthorName}
\hypersetup{pdfauthor={\AuthorName}}
\date{}

\newcounter{qrkref}
\newcommand{\QRKentry}[1]{\par\noindent\refstepcounter{qrkref}\label{ref:#1}[\theqrkref]}
\newcommand{\QRKcite}[2][]{[\ref{ref:#2}\if\relax\detokenize{#1}\relax\else, #1\fi]}

\begin{document}
\input{front/title}
\input{front/abstract}
\input{sections/01-introduction}
\input{sections/02-related-work}
\input{sections/03-preliminaries}
\input{sections/04-framework}
\input{sections/05-building-blocks}
\input{sections/06-matching}
\input{sections/07-vertex-cover}
\input{sections/08-paths-cycles-packing}
\input{sections/09-discussion}
\input{sections/10-conclusion}
\input{front/acknowledgments}
\input{appendices/A-packing}
\input{appendices/B-workflows}
\input{appendices/C-background}
\input{appendices/D-alternatives}
\input{references}
\end{document}

%% file: front/title.tex
\section{\texorpdfstring{\centering Quantum Representative
Kernelization:\\A Framework for Parameterized
Quantum Query
Algorithms}{Quantum Representative Kernelization: A Framework for Parameterized Quantum Query Algorithms}}\label{quantum-representative-kernelization-a-framework-for-parameterized-quantum-query-algorithms}

{\centering\textbf{\AuthorName}\footnote{Email: \href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}}

\par}

%% file: front/abstract.tex
\pdfbookmark[2]{Abstract}{qrkabstract}
\begin{abstract}
\label{abstract}
\setlength{\parindent}{0pt}
\setlength{\parskip}{4pt}

Quantum Representative Kernelization (QRK) retains candidates that can
jointly fill the roles of a witness. The candidate endpoints of a
maximum matching preserve every jointly feasible role set. Capped
neighborhoods suffice for bounded-size sets.

Given adjacency queries to an \(n\)-vertex graph, we find \(k\) disjoint
edges or report that none exist in
\(O(n\sqrt k+k^{7/4}+\min\{k^2,n\sqrt{k\log(2+n)}\})\) queries for
\(1\le k\le\lfloor n/2\rfloor\). This is optimal up to constants for
\(k=O(n^{2/3})\) and within a factor \(O(\sqrt{\log(2+n)})\) through
\(k\le n^{4/5}\). For \(1\le k\le n-3\), we find a vertex cover of size
at most \(k\) or report that none exists in \(O(n\sqrt k+k^2)\) queries.
In concurrent work, Senge reports the same bound via a half-integral
kernel.

On an \(s\times t\) bipartite graph with \(1\le k\le s\le t\), we return
\(k\) disjoint edges or a smaller maximum matching in
\(O(\sqrt{stk}+k^2)\) queries and prove an \(\Omega(\sqrt{stk})\)
decision lower bound. Returning a maximum matching with all its matched
columns costs \(\Theta(s\sqrt t+s^2)\). A separate cutting-plane
algorithm uses \(O(s^{3/2}\sqrt{\log(2+s)})\) queries for balanced
maximum matching.

Applications include paths, cycles and fixed-pattern packing with a
supplied vertex cover. For workflow satisfiability under
user-independent constraints, one reduced user set preserves every
feasible task partition. With \(h\) tasks fixed, search and decision for
\(b\) users cost \(\Theta_h(\sqrt b)\) queries.

\textbf{Keywords:} quantum query complexity; parameterized algorithms;
kernelization; bipartite matching; representative sets; transversal
matroids
\end{abstract}

%% file: sections/01-introduction.tex
\subsection{1. Introduction}\label{sec:intro}

Suppose we know a small vertex cover \(C\) of a graph. Every edge meets
\(C\), but learning which of the other vertices are adjacent to it can
still take \(|C|(n-|C|)\) queries. How much of this information do we
need to find a solution?

Consider a matching. A vertex outside \(C\) can serve as the partner of
a core vertex. Keeping one neighbor per core vertex may fail if two
vertices keep the same partner. What matters is which groups can find
\textbf{distinct} partners simultaneously. A vertex cover poses a second
difficulty. Even when a reduction preserves the optimum size, a minimum
cover of the smaller graph may miss an edge to a discarded vertex.

We call our approach \emph{Quantum Representative Kernelization} (QRK).
It asks which outside vertices must be retained, which of their edges
must be learned and how a solution on the retained vertices yields a
solution on the input. We count quantum queries to individual input
bits.

\subsubsection{1.1 From partners to
demands}\label{from-partners-to-demands}

A \emph{demand} describes a role in a solution. In
\hyperref[fig:qrk-overview]{Figure 1}, each demand can use any adjacent
candidate. Replacing a candidate may require reassigning several roles
at once. The \emph{transversal rank} of a group of demands counts how
many of them can be filled simultaneously.

Keeping the candidate endpoints of a maximum matching preserves every
rank \QRKcite{7}. When at most \(m\) demands arise together, keeping \(m\)
neighbors per demand (or all if fewer) preserves their simultaneous
realizability \QRKcite{8}. We can then apply the endpoint rule to the
recorded choices without querying the input again.

\input{figures/01-overview}

\subsubsection{1.2 Results and scope}\label{results-and-scope}

\textbf{Rectangular matching.} For \(a\) rows and \(b\) columns write
\(s=\min\{a,b\}\) and \(t=\max\{a,b\}\). We combine the cutting planes
of \QRKcite{3} with the caching and nonedge predictions of \QRKcite{12}.
Counting queries and discoveries across the entire loop gives the first
bound in \hyperref[thm:rect-bmm]{Theorem 5.6}. The second algorithm
learns complete columns as it augments the matching. The output
requirement determines which approach is useful.

\begin{itemize}
\tightlist
\item
  For a target \(1\le k\le s\), adapting the candidate paths of \QRKcite{19}
  gives \(O(\sqrt{stk}+k^2)\) queries, optimal for \(st\ge k^3\)
  (\hyperref[thm:rect-target]{Theorem 5.7}).
\item
  For maximum matching, the upper and lower bounds agree up to constants
  when \(t\ge s^2\) and differ by a factor \(O(\sqrt{\log(2+s)})\) in
  the balanced case (\hyperref[cor:rect-opt]{Corollary 5.8}).
\item
  Returning a maximum matching and its complete matched columns costs
  \(\Theta(\sqrt{abs}+as)\) (\hyperref[thm:rect-columns]{Theorem 5.9}).
\end{itemize}

\textbf{Graph search.} We write \(\mathcal Q_{\mathrm{search}}\) for the
bounded-error cost of returning an explicit solution or reporting that
none exists. Matching queries the reduced graph through its labels.
Vertex Cover reads the reduced graph and chooses a minimum cover with
the fewest outside vertices (\hyperref[lem:vc-tie]{Lemma 7.5}). Its
decision bound also follows from \QRKcite[Theorem 1.9]{19} and classical
crown reduction \QRKcite{27}. \hyperref[app:alternatives]{Appendix D} gives
the search argument.

\textbf{Table 1. Search bounds for solution size \(k\).} Assume
\(1\le k\le\lfloor n/2\rfloor\) for Matching and \(1\le k\le n-3\) for
Vertex Cover. Write \(D_k=\min\{k^2,n\sqrt{k\log(2+n)}\}\) for the
Matching extraction term. See \hyperref[thm:k-vc]{Theorem 7.7} for the
extreme Vertex Cover cases.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2099}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4568}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Problem
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Terao--Mori \QRKcite{1}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
QRK
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Matching & \(O(n\sqrt k+k^2)\) & \(O(n\sqrt k+k^{7/4}+D_k)\) \\
Vertex Cover & \(O(n\sqrt k+k^{3/2}\sqrt n)\) & \(O(n\sqrt k+k^2)\) \\
\end{longtable}

The Vertex Cover entry in the QRK column also gives the bound reported
in \QRKcite{30}. The decision lower bound \(\Omega(n\sqrt k)\) of \QRKcite{1}
applies to Matching for \(1\le k\le\lfloor n/2\rfloor\) and to Vertex
Cover for \(1\le k\le(1-\varepsilon)n\) with fixed \(0<\varepsilon<1\).
Both QRK algorithms are optimal up to constants for positive
\(k=O(n^{2/3})\). For Matching the gap is at most
\(O(\sqrt{\log(2+n)})\) through \(k\le n^{4/5}\)
(\hyperref[cor:k-matching-range]{Corollary 6.3}).

\newpage

\textbf{Table 2. Search bounds for a supplied vertex cover of size
\(\ell\).}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2692}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4487}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2821}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Application
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
QRK queries
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Final outside labels
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Paths and cycles & \(O(\ell^{5/2}\sqrt n+\ell^2)\) & \(O(\ell^2)\) \\
\(H\)-Packing & \(O_H(\ell^{\Delta+1/2}\sqrt n+\ell^2)\) &
\(O_H(\ell^\Delta)\) \\
\end{longtable}

The first row covers Long Cycle, Long Path, Disjoint Cycles and Disjoint
Paths. The second assumes fixed \(H\) with \(\Delta=\Delta(H)\ge1\).
Either algorithm may instead read the graph in \(O(n\ell)\) queries. For
a fixed cover size, \hyperref[cor:pair-fixed]{Corollary 8.7} and
\hyperref[cor:h-packing-fixed]{Corollary 8.11} identify the targets or
families with square-root query complexity.

\textbf{Beyond graphs.} In workflow satisfiability a user may perform
several tasks. Treating each group assigned to one user as a demand lets
one reduced user set preserve every feasible grouping under a
user-independent policy (\hyperref[sec:non-graph-scope]{Section 9.5}).

\par

%% file: figures/01-overview.tex
\begin{figure}[H]
\phantomsection\label{fig:qrk-overview}
\centering
\begin{tikzpicture}[
  >=Stealth,
  core/.style={draw,rounded corners,minimum width=22mm,minimum height=12mm,align=center},
  smallnode/.style={circle,draw,minimum size=5.5mm,inner sep=0pt,font=\small},
  retained/.style={circle,draw,fill=black!8,minimum size=5.5mm,inner sep=0pt,font=\small},
  group/.style={draw,rounded corners,inner sep=4mm},
  incidence/.style={line width=0.45pt},
  original/.style={dashed,line width=1.05pt},
  replacement/.style={line width=1.2pt},
  edgelabel/.style={font=\scriptsize,fill=white,inner sep=1.2pt}
]
  \node[core] (core) at (-4.4,0) {$C$\\[-1mm]{\scriptsize small core}};

  \node[smallnode] (d1) at (-1.8,0.85) {$d_1$};
  \node[smallnode] (d2) at (-1.8,0) {$d_2$};
  \node[smallnode] (d3) at (-1.8,-0.85) {$d_3$};
  \node[group,fit=(d1)(d2)(d3)] (D) {};
  \node[font=\small,anchor=south] at ([yshift=1.5mm]D.north) {$D$};

  \node[retained] (q1) at (0.9,0.85) {$q_1$};
  \node[retained] (q2) at (0.9,0) {$q_2$};
  \node[retained] (q3) at (0.9,-0.85) {$q_3$};
  \begin{scope}[on background layer]
    \node[group,fill=black!3,fit=(q1)(q2)(q3)] (Q) {};
  \end{scope}
  \node[font=\small,anchor=south,align=center] at ([yshift=2.6mm]Q.north) {$Q$\\[-0.7mm]{\scriptsize retained representatives}};

  \node[smallnode] (u4) at (3.5,0.42) {$u_4$};
  \node[smallnode] (u5) at (3.5,-0.42) {$u_5$};
  \node[draw,dashed,rounded corners,inner sep=3mm,fit=(u4)(u5)] (discard) {};
  \node[font=\small,anchor=south,align=center] at ([yshift=2.6mm]discard.north) {$U\setminus Q$\\[-0.7mm]{\scriptsize discarded}};

  \draw[->] (core.east) -- node[pos=0.42,above=4pt,font=\scriptsize,fill=white,inner sep=1pt]{defines} (D.west);
  \draw[incidence] (d2) -- (u4);
  \draw[incidence] (d3) -- (u5);
  \draw[replacement] (d1) -- node[pos=0.58,above=5pt,edgelabel]{replacement} (q1);
  \draw[replacement] (d2) -- (q2);
  \draw[replacement] (d3) -- (q3);
  \draw[original] (d1) -- node[pos=0.74,above=4pt,edgelabel]{original use} (u4);

  \node[font=\scriptsize,align=center] at (1.35,-2.12) {the realization $d_1\mapsto u_4$ is rerouted to $d_1\mapsto q_1$ before $U\setminus Q$ is discarded};
\end{tikzpicture}
\caption{QRK core--demand--candidate decomposition. The dashed edge shows an original realization using a candidate that will be discarded; the solid edge to $q_1$ shows its representative reroute. The other solid edges illustrate demands whose realizations already lie in $Q$.}
\end{figure}

%% file: sections/02-related-work.tex
\subsection{2. Related Work}\label{sec:related}

\subsubsection{2.1 Quantum query
kernelization}\label{quantum-query-kernelization}

Terao and Mori introduced quantum query kernelization \QRKcite{1}. We cite
the full version as \QRKcite{19}. Table 1 compares search guarantees. They
suggest using other matching algorithms when \(k\) is large and keeping
a kernel accessible by oracle. Section 6 combines both ideas by running
Kimmel and Witter \QRKcite{5} on fewer than \(4k\) retained vertices.

\textbf{Concurrent Vertex Cover result.} Senge \QRKcite[Section
10.33.34]{30} reports the same \(O(n\sqrt k+k^2)\) search guarantee and
the same optimal range through \(k=O(n^{2/3})\) for positive budgets. In
that approach a maximum matching in the bipartite double cover and
alternating reachability give a minimum bipartite vertex cover.
Averaging the two copies of each vertex gives an optimal half-integral
solution of the vertex-cover linear program. The Nemhauser--Trotter
theorem \QRKcite{31} and its kernelization application \QRKcite{42} allow one to
keep the vertices of weight one, discard those of weight zero and solve
the graph induced by the half-valued vertices. Any cover of that graph
extends by adding the weight-one vertices.

Our induced graph retains the original budget. We can either break ties
during optimization or repair any minimum cover afterwards
(\hyperref[lem:vc-lifting]{Lemma 7.6}). Section 7.4 relates this
reduction to the half-integral one. Our proof is independent of the
reported bound. The classical sparsification barrier \QRKcite{4} discussed
in \QRKcite{1} concerns polynomial-time compression. Section 9.3 addresses
the separate query cost of reading a residual graph.

\subsubsection{2.2 Quantum bipartite matching and decision-tree
simulation}\label{sec:quantum-bmm-related}

Blikstad et al.~\QRKcite[full version, Theorem 1.3]{3} obtain
\(O(n^{3/2}\log^2 n)\) edge queries for balanced bipartite matching with
\(n\) vertices per side. Their optimization and matching recovery
underlie Lemmas 5.1 and 5.2. Cheng et al.~\QRKcite[Section 5.2, Algorithm
3]{32} also search for edges certifying progress in a communication
protocol, where the cost counts exchanged bits.

Lin and Lin \QRKcite[Section 6.2]{12} cache answers and predict absent
edges. We count mistakes in a single rectangular tree (Lemma 5.3),
avoiding amplification across successive searches \QRKcite{14}. Section 3.3
derives the prediction bound \QRKcite{12}, \QRKcite{18} from the weighted
leaf-recovery theorem \QRKcite[Definition 1.5, Program 1 and Theorem
1.6]{28}. The same theorem lets us charge separately for scans and
complete columns.

\textbf{Comparison via assignment.} For minimum-cost perfect assignment
with integer costs from zero to \(C\), where \(1\le C\le n\), Senge
\QRKcite[assignment result, Theorem 1]{30} reports a query bound of \[
O(n^{3/2}\sqrt{C\log(nC)}\log n).
\] Give original edges cost zero and nonedges cost one. One adjacency
query and a local bit flip implement a cost query. Every matching of
size \(r\) extends to a complete assignment of cost at most \(n-r\), and
an assignment of cost \(c\) contains \(n-c\) original edges. Thus the
optimum cost is \(n-\nu(G)\). Reading the \(n\) assigned pairs recovers
a maximum matching. For \(C=1\) the reported bound would therefore imply
\(O(n^{3/2}\log^{3/2}n)\) queries. We use this preprint claim only for
comparison.

\subsubsection{2.3 General maximum
matching}\label{sec:general-matching-related}

Lin and Lin \QRKcite{12} give an \(O(n^{7/4})\) bipartite algorithm and
Kimmel and Witter \QRKcite{5} obtain that bound on general graphs. We use
the latter as published. Terao and Mori \QRKcite{19} report a general-graph
estimate \(O(\nu(G)^{1/4}n^{3/2})\). Their explicit reduction of the
Hopcroft--Karp phase count from \(O(\sqrt n)\) to \(O(\sqrt{\nu(G)})\)
\QRKcite{12}, \QRKcite{13} concerns bipartite graphs. Our results do not require
the size-sensitive general-graph estimate.

Direct substitution of \(s+t\) vertices in \QRKcite[Theorems 1.5 and
1.9]{19} gives \(O(t\sqrt k+k^2)\) for threshold and \(O(t\sqrt s+s^2)\)
for positive maximum matching size. \hyperref[thm:rect-target]{Theorem
5.7} instead analyzes the rectangular scans in \QRKcite[Algorithms 5 and
6]{19} together. Lemma 5.5 gives a separate construction for complete
columns.

\subsubsection{2.4 Classical matching and representative
compression}\label{sec:related-representatives}

Bodlaender, Jansen and Kratsch \QRKcite[Theorem 2]{7} preserve matchable
subsets by restricting one side to maximum-matching endpoints. In their
notation \(X=U\), \(Y=D\) and \(X_M=Q\). Section 5.2 gives the rank
formulation. Here \emph{representative} refers specifically to
simultaneous assignment. For representative families preserving
extensions in matroids see \QRKcite{22}, \QRKcite{23}, \QRKcite{24}.

\textbf{Vertex Cover.} A crown is an independent set together with its
neighborhood, the head, and a matching saturating the head into the
independent set. Abu-Khzam et al.~\QRKcite[Theorem 7]{27} use a maximal
matching and a maximum cross matching to obtain a \(3k\) bound. They
delete the crown and charge the head against the budget. We keep the
core and the matched outside vertices, then recover a cover without
inspecting the discarded columns.

\textbf{Paths and cycles.} Our pair demands, duplicated labels,
universal vertex and terminal promotion follow \QRKcite[Rule 1, Theorem 3
and Corollary 1]{7}. Section 8 attains the same quadratic vertex scale by
capping lists before selecting endpoints. The query analysis counts only
the incidences needed to reconstruct a witness.

\textbf{Packing.} Fomin, Jansen and Pilipczuk \QRKcite[Algorithm 1, Theorem
3 and Corollary 2]{8} mark vertices by adjacencies and nonadjacencies to
small subsets of the cover. For non-induced copies only positive tests
are needed. Their \(O_H(\ell^{\Delta(H)+1})\) vertex bound matches our
raw label count. Composing with \QRKcite{7} gives the final count in Table
2, for which we make no priority claim. Koana and Kumabe \QRKcite{9}
parameterize by packing size and construct small covers in their
reductions. Here the cover is supplied, and the lower bound measures
input queries.

\par

%% file: sections/03-preliminaries.tex
\subsection{3. Preliminaries}\label{sec:prelim}

\subsubsection{3.1 Query model}\label{query-model}

For a simple undirected graph \(G=(V,E)\) with \(|V|=n\), we use the
standard adjacency-matrix oracle. On basis states it acts as \[
O_G:|u,v,b\rangle\longmapsto |u,v,b\oplus A_G(u,v)\rangle,
\] where \(A_G(u,v)=1\) exactly when \(\{u,v\}\in E\).

We have \(A_G(u,v)=A_G(v,u)\) and \(A_G(u,u)=0\), leaving \(\binom n2\)
independent bits. A bipartite oracle for \(B=(L,Y,E)\) has one bit per
pair in \(L\times Y\).

\textbf{Simulating known and input-dependent entries.} Suppose each
requested bit is a known constant or a bit of a nonempty input string,
with the case and index computable from the address. On a variable
branch route the XOR oracle to that index and the actual answer qubit.
On a constant branch use index one and a spare qubit in
\(|+\rangle=(|0\rangle+|1\rangle)/\sqrt2\). XOR leaves this qubit
unchanged. Make one ordinary query, undo the routing, XOR the known
constant locally on constant branches and uncompute the address
information. This implements the required oracle on superpositions, even
if several addresses use one input bit. An entirely known table requires
no queries.

Only calls to the input oracle count. Reversible computation on labels
and stored answers is free, as is classical search, even if exponential
in the parameter. Section 9.5 specifies the workflow oracle. All quantum
algorithms have bounded error. For outputs with several valid answers,
see \hyperref[rem:qrk-error-composition]{Remark 5.10}. We use
\(\log(2+n)\) in finite bounds and \(\log n\) for asymptotic
comparisons.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.2323}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.7677}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(n\) & Number of vertices of the input graph \(G\) \\
\(k\) & Requested solution-size parameter for \(k\)-Matching or
\(k\)-Vertex-Cover \\
\(X\), \(\ell=\lvert X\rvert\) & Supplied vertex cover and its size in
\([\mathrm{vc}]\) problems \\
\(C\) & Small core retained by QRK. \\
\(U\) & Candidate remainder; for a supplied cover we often write
\(I=V(G)\setminus X\) \\
\(D\) & Demand set \\
\(m\) & Truncation level in capped QRK: the largest simultaneous
demand-set size that must be preserved \\
\(Q\subseteq U\) & Representative subset retained from the remainder \\
\(B\) & Generic bipartite graph; subscripts such as \(B_\times\) and
\(B_R\) identify specific auxiliary graphs; the calligraphic
\(\mathcal B\) in Lemma 5.1 is only a geometric box \\
\(r_B(S)\); \(r_Y(S)\) & Transversal rank of \(S\) in bipartite graph
\(B\); for the framework demand graph \(B_R\),
\(r_Y(S):=r_{B_R[D,Y]}(S)\) for \(Y\subseteq U\) \\
\(\lambda\) & Target number of vertices for Long Cycle and Long Path \\
\(\nu(G)\) & Maximum matching size of \(G\) \\
\(\tau(G)\) & Minimum vertex-cover size of \(G\) \\
\(p\) & Local request count in packing/path sections, such as packing
size or number of terminal pairs \\
\(n'\) & Number of vertices in the residual graph in Section 6.2 \\
\(h\), \(\Delta(H)\) & \(\lvert V(H)\rvert\) and the maximum degree of
the fixed pattern graph \(H\) \\
\(h_0\), \(h_+=h-h_0\) & Numbers of isolated and non-isolated vertices
of \(H\), respectively \\
\end{longtable}

\subsubsection{3.2 Matchings and transversal
rank}\label{matchings-and-transversal-rank}

A matching consists of pairwise disjoint edges. It is \emph{maximal} if
no edge can be added and \emph{maximum} if its size equals \(\nu(G)\).
It saturates the vertices it touches. In \(B=(L,Y,E)\) let \(r_B(S)\) be
the largest number of vertices of \(S\subseteq L\) matchable to distinct
vertices of \(Y\). These matchable subsets form a transversal matroid
\QRKcite{21}, \QRKcite{39}. By Hall's theorem \QRKcite{17},
\(|S|-r_B(S)=\max_{T\subseteq S}(|T|-|N_B(T)|)\), where \(N_B(T)\)
denotes the neighbors of \(T\). \hyperref[app:background]{Appendix C}
illustrates these facts and the geometry used in Section 5.

\subsubsection{3.3 Vertex covers and binary query
trees}\label{vertex-covers-and-binary-query-trees}

A set \(C\subseteq V(G)\) is a \emph{vertex cover} if every edge of
\(G\) has at least one endpoint in \(C\). We write \(\tau(G)\) for the
minimum vertex-cover size.

The vertices outside a vertex cover form an independent set. In
bipartite graphs Kőnig's theorem \QRKcite{17} gives \(\tau(B)=\nu(B)\). The
fractional minimum is the same, since summing \(x_u+x_v\ge1\) over a
maximum matching lower-bounds every feasible nonnegative cover by
\(\nu(B)\).

\textbf{Binary query trees.} Each answer selects a child of the current
node. The resulting leaf records the output.

The prediction bound of \QRKcite{12}, \QRKcite{18} follows for binary trees from
\hyperref[lem:weighted-tree]{Lemma 5.4}. Given positive upper bounds
\(T\) on depth and \(g\) on mistakes, charge \(\sqrt{g/T}\) for a
correct prediction and \(\sqrt{T/g}\) for a mistake. These reciprocal
charges total at most \(2\sqrt{Tg}\) on every path. If either bound is
zero the leaf is known. We use this argument throughout for binary
scans. Section 9.5 uses a nonbinary tree whose answers are entire
authorization columns.

\subsubsection{3.4 Supplied-vertex-cover
parameterization}\label{sec:vc-baseline}

In a \([\mathrm{vc}]\) problem we are given a vertex cover \(X\) of size
\(\ell\). Since \(I=V(G)\setminus X\) is independent, reading the
\(\binom\ell2\) pairs in \(X\) and \(\ell(n-\ell)\) cross pairs learns
the entire graph in at most \(n\ell\) queries.

\subsubsection{3.5 Elementary lower bounds for supplied-vertex-cover
problems}\label{sec:vc-lower-bounds}

\phantomsection\label{prop:vc-or-lower}{} \textbf{Proposition 3.1}
(Supplied-cover lower bounds). For \(n\ge\ell\ge4\), each of Long Cycle,
Long Path, Disjoint Cycles and Disjoint Paths requires
\(\Omega(\sqrt{n\ell})\) bounded-error decision queries on graphs
supplied with a cover of size exactly \(\ell\).

\emph{Proof.} Give each optional edge its own input bit. We arrange that
one present edge suffices and that there are \(\Theta(n\ell)\) optional
edges. Each adjacency query costs one bit query by Section 3.1.

\textbf{Cycles and long paths.} Take \(X=\{c\}\cup A\). If
\(\ell\le n/2\), make a star centered at \(c\) on all vertices and allow
the \((\ell-1)(n-\ell)\) edges of \(A\times I\). Otherwise make the star
on \(X\) alone, leave \(I\) isolated and allow the \(\binom{\ell-1}2\)
pairs in \(A\). In both cases every edge meets \(X\). Initially there is
no cycle or four-vertex path. Any optional edge \(xy\) gives the
triangle \(c,x,y,c\) and path \(z,c,x,y\) for
\(z\in A\setminus\{x,y\}\), which exists since \(|A|\ge3\).

\textbf{One prescribed path.} Take terminals \(s,t\in X\). When
\(\ell\le n/2\), let \(A=X\setminus\{s,t\}\) and \(B=I\). Otherwise
split \(X\setminus\{s,t\}\) as evenly as possible into \(A,B\), leaving
\(I\) isolated. Join \(s\) to \(A\) and \(t\) to \(B\). An \(s\)--\(t\)
path exists exactly when some optional edge of \(A\times B\) is present.
All edges meet \(X\). The product \(|A||B|\) is \((\ell-2)(n-\ell)\) or
\(\lfloor(\ell-2)^2/4\rfloor\), respectively.

All four counts are \(\Theta(n\ell)\) in their stated ranges. The OR
lower bound \QRKcite{11} proves the claim. \(\square\)

\phantomsection\label{rem:vc-lower-novelty}{} \textbf{Remark 3.2}
(Scope). These reductions use a triangle, a four-vertex path, one cycle
or one terminal pair. They give no dependence on larger targets.

\par

%% file: sections/04-framework.tex
\subsection{4. The Quantum Representative Kernelization
Framework}\label{sec:framework}

\subsubsection{4.1 Demands, assignments and
representatives}\label{demands-assignments-and-representatives}

After preprocessing an instance \(\mathcal I\), fix a core \(C\),
candidates \(U\) and demands \(D\). The \emph{demand interface}
\((D,U,R)\) specifies which candidates fill each role. Its implicit
bipartite graph \(B_R=(D,U,E_R)\) contains \(du\) precisely when
\(R(d,u)=1\).

\textbf{Indexing.} We have reversible indices for \(a=|D|\) distinct
demands (including separately indexed copies) and up to \(b\) distinct
candidates. Each candidate has a unique index that decodes to its
original label. Padding uses isolated labels. The cost \(\gamma\) of a
clean query to \(R\) includes indexing, membership tests, evaluation and
uncomputation. Charge separately for preparing indices and decoding
output labels. Write \[
N_R(d):=\{u\in U:R(d,u)=1\}.
\]

A set \(S\subseteq D\) is \emph{simultaneously realizable} in
\(Y\subseteq U\) if some injection \(\phi:S\to Y\) satisfies
\(R(d,\phi(d))=1\) for every \(d\in S\). Write
\(r_Y(S)=r_{B_R[D,Y]}(S)\). Realizability means \(r_Y(S)=|S|\).

\textbf{Definition 4.1} (Transversal-complete representative set). A
subset \(Q\subseteq U\) is \emph{transversal-complete for \(D\)} if \[
r_Q(S)=r_U(S)\qquad\forall S\subseteq D.
\] Equivalently, every demand set is simultaneously realizable in \(U\)
if and only if it is simultaneously realizable in \(Q\).

\subsubsection{4.2 Replacement and
lifting}\label{replacement-and-lifting}

An assignment fills the roles. To obtain a solution we must also
preserve the constraints connecting those roles.

Fix an instance \(\mathcal I\) with interface \((C,U,D,R)\). An
application specifies the core information \(K\), including any fixed
parameters, terminal labels and core relations needed by the problem.
For \(Q\subseteq U\) it specifies one or both of the following retained
instances.

\begin{itemize}
\tightlist
\item
  The \emph{induced instance} \(\mathcal I[Q]\) restricts the input to
  \(C\cup Q\) with all relations on those objects available.
\item
  For a set \(E^\circ\subseteq\{(d,q)\in D\times Q:R(d,q)=1\}\) of
  certified incidences, the \emph{certified instance}
  \(\mathcal I^\circ[Q,E^\circ]\) retains \(K\), the labels in \(Q\) and
  the positive facts certified by \(E^\circ\). The application specifies
  the facts \(P(d,q)\) implied by each positive incidence. For example,
  a connector demand \(d=\{x,y\}\) certifies both edges \(xq\) and
  \(yq\). Unrecorded edges are omitted from the certified graph and may
  still exist in the input.
\end{itemize}

\textbf{Definition 4.2} (Exact-use replacement and lifting). Fix the
retained model and the class of original witnesses to be preserved. The
problem admits \emph{QRK replacement} in this model if the following
conditions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exact use.} Each such witness \(w\) has a description
  consisting of a template \(T\), a set \(S\subseteq D\) and an
  injective realization \(\phi:S\to U\). The template fixes the core
  part of \(w\) and identifies the slots to be filled by the demands.
  Writing \(T[\phi]=w\), we require that \(\phi(S)\) be exactly the set
  of candidate objects used by \(w\).
\item
  \textbf{Replacement in the retained instance.} For every
  \(Q\subseteq U\) and every injective realization \(\psi:S\to Q\) of
  those demands, keep \(T\) fixed and fill its slots with \(\psi\). In
  the induced model, \(T[\psi]\) must be feasible in \(\mathcal I[Q]\).
  In the certified model, for every allowed \(E^\circ\) containing all
  \((d,\psi(d))\) for \(d\in S\), \(T[\psi]\) must be feasible in
  \(\mathcal I^\circ[Q,E^\circ]\). Its validity must follow from the
  template, retained labels, core information and the facts
  \(P(d,\psi(d))\) for the chosen incidences, without relying on
  unrecorded input relations. In either model the new witness must have
  the same objective value as \(w\) whenever a value is being preserved.
\item
  \textbf{Lifting to the input.} Every feasible witness of the retained
  instance, including one produced independently of the templates above,
  must lift to a feasible witness of \(\mathcal I\) with the same
  objective value when applicable. For search, the application gives the
  lifting procedure and accounts for any additional queries.
\end{enumerate}

Here and below the empty demand set is allowed. In that case the core
information must suffice for a core-only witness in the certified model.
For subgraph witnesses that remain valid when vertices and edges are
added, the identity map gives condition 3. Section 7 treats Vertex Cover
separately because adding edges can invalidate a cover.

Condition 2 excludes unrecorded side conditions. For instance, retaining
one neighbor of \(x\) preserves a single demand for a neighbor but can
invalidate a requirement that \(x\) have degree at least two.

\subsubsection{4.3 Full-rank construction}\label{full-rank-construction}

\phantomsection\label{thm:generic-qrk}{} \textbf{Theorem 4.3} (Full-rank
matching-endpoint construction). Under the indexing convention of
Section 4.1, let \((D,U,R)\) be a demand interface with \(|D|=a\) and
\(|U|\le b\). Suppose a clean coherent query to \(R\) can be implemented
using at most \(\gamma\) queries to the original input oracle. Let \[
s:=\min\{a,b\},\qquad t:=\max\{a,b\}.
\] Then, with bounded error, one can construct a transversal-complete
set \(Q\subseteq U\) with \(|Q|=\nu(B_R)\le\min\{a,b\}\) using \[
O\!\left(
\gamma\min\left\{
\sqrt{ab(a+b)\log(2+a+b)},\;s\sqrt{t}+s^2
\right\}
\right)
\] queries to the original oracle.

\emph{Proof.} Use the \(a\times b\) graph obtained by padding \(B_R\) as
in Remark 4.5. Isolated padded positions cannot be matched. If \(ab=0\),
take \(Q=\varnothing\). Otherwise run the rectangular maximum-matching
algorithm of \hyperref[thm:rect-bmm]{Theorem 5.6}, paying a factor
\(\gamma\) for each demand-oracle query. Let \(M\) be the returned
maximum matching and let \(Q:=V(M)\cap U\). Then
\(|Q|=|M|=\nu(B_R)\le\min\{a,b\}\). By
\hyperref[thm:rank-preservation]{Theorem 5.13}, \[
r_Q(S)=r_U(S)\qquad\forall S\subseteq D,
\] so \(Q\) is transversal-complete. \(\square\)

\phantomsection\label{cor:full-rank-preservation}{} \textbf{Corollary
4.4} (Preservation from a full-rank representative). Assume Definition
4.2 for the chosen model. Let \(Q\subseteq U\) be transversal-complete.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the induced model every original witness in the specified class can
  be rerouted into \(\mathcal I[Q]\).
\item
  In the certified model suppose the graph \((D,Q,E^\circ)\) realizes
  every demand set arising from the specified class. Then every witness
  in that class can be rerouted into \(\mathcal I^\circ[Q,E^\circ]\).
  Equality of all ranks with the original demand graph is sufficient for
  this hypothesis.
\end{enumerate}

In either case every feasible retained witness lifts to the input. Both
directions preserve the objective value when applicable. Consequently
feasibility is equivalent when the class contains a witness on every
feasible input, and optimum values agree when the class includes an
optimum on each feasible input.

\emph{Proof.} Write an original witness as \(T[\phi]\) by condition 1.
The injection \(\phi\) shows that \(r_U(S)=|S|\). In the induced case
\(r_Q(S)=|S|\) supplies an injection \(\psi\) into \(Q\). In the
certified case choose \(\psi\) in \((D,Q,E^\circ)\) by the additional
hypothesis. Condition 2 now gives feasibility of \(T[\psi]\) in the
chosen retained instance with the required value. Conversely, apply
condition 3 to any feasible retained witness. Applying the two
directions to optimal witnesses proves the value assertion. \(\square\)

The endpoint construction of Theorem 4.3 provides the labels \(Q\). Its
matching edges alone need not provide the certified relation in part 2.
For example, if two demands share one candidate, either demand alone is
realizable, but a matching records only one of the two incidences.

The parameter \(\gamma\) counts a clean reversible implementation, not
merely classical evaluation of \(R\). If a predicate is computed from
\(r\) queried input bits, the straightforward
compute--evaluate--uncompute implementation uses at most \(2r\)
input-oracle calls.

\phantomsection\label{rem:qrk-padding}{} \textbf{Remark 4.5} (Padding
the candidate universe with isolated labels). Extend \(R\) by zero
outside \(U\). Isolated candidates change no rank, so we may scan all
\(n\) graph labels and exclude core vertices using stored membership
bits.

\subsubsection{4.4 Truncated and capped
representatives}\label{sec:truncated-qrk}

If every relevant solution uses only a bounded number of candidates,
preserving the entire rank function may be unnecessary.

\phantomsection\label{def:truncated-representative}{} \textbf{Definition
4.6} (\(m\)-truncated representative set). A set \(Q\subseteq U\) is
\emph{\(m\)-truncated for \(D\)} if every \(S\subseteq D\) with
\(|S|\le m\) that is simultaneously realizable in \(U\) is also
simultaneously realizable in \(Q\).

\phantomsection\label{thm:truncated-qrk}{} \textbf{Theorem 4.7}
(Capped-neighborhood construction). Under the indexing convention of
Section 4.1, let \((D,U,R)\) be a demand interface with \(|D|=a\) and
\(|U|\le b\), and let \(m\) be an integer with \(0\le m\le b\). For
every demand \(d\), choose \[
Q_d\subseteq N_R(d),\qquad |Q_d|=\min\{m,|N_R(d)|\},
\] and let \(Q:=\bigcup_{d\in D}Q_d\). Define the \emph{certified capped
relation} \[
R_{\mathrm{cap}}:=\{(d,q):q\in Q_d\}.
\] Then every set of at most \(m\) demands that is simultaneously
realizable in \(U\) is simultaneously realizable using only edges of
\(R_{\mathrm{cap}}\). Moreover \(|Q|\le am\).

If a clean coherent demand query costs at most \(\gamma\)
original-oracle queries, the family \((Q_d)_{d\in D}\) and its certified
incidences can be constructed with bounded error using \[
O\!\left(\gamma a\sqrt{mb}\right)
\] queries to the original oracle.

\emph{Proof.} The case \(m=0\) is immediate, so assume \(m\ge1\). Take
any simultaneously realizable \(S\subseteq D\) with \(|S|\le m\). We
verify Hall's condition in the certified capped graph. Fix
\(T\subseteq S\). If some \(d\in T\) has at least \(m\) candidates, then
\(|Q_d|=m\), so \[
\left|\bigcup_{t\in T}Q_t\right|\ge m\ge |S|\ge|T|.
\] Otherwise every \(t\in T\) has fewer than \(m\) candidates, so
\(Q_t=N_R(t)\). Hall's condition for the original realization gives \[
\left|\bigcup_{t\in T}Q_t\right|
=
\left|\bigcup_{t\in T}N_R(t)\right|
\ge |T|.
\] Thus Hall's condition holds in the certified capped graph, and \(S\)
is realizable there.

For construction, scan the candidate labels for each demand in a fixed
order and stop after finding \(m\) satisfying candidates. The resulting
classical decision tree has depth at most \(ab\). Under the guessing
rule ``\(R(d,u)=0\),'\,' at most \(am\) guesses are wrong. The
prediction bound from \hyperref[lem:weighted-tree]{Lemma 5.4}, as
derived in Section 3.3, gives \[
O\!\left(\sqrt{(ab)(am)}\right)=O\!\left(a\sqrt{mb}\right)
\] demand-oracle queries. Multiplying by \(\gamma\) gives the stated
original-query bound. The output records each retained candidate
together with the demand for which its positive incidence was found,
which is exactly \(R_{\mathrm{cap}}\). \(\square\)

\phantomsection\label{cor:truncated-preservation}{} \textbf{Corollary
4.8} (Preservation from capped representatives). Assume Definition 4.2
for the chosen model and suppose every original witness in the specified
class uses at most \(m\) candidate objects. Let \(Q\) and
\(R_{\mathrm{cap}}\) satisfy Theorem 4.7. Each witness in that class can
be rerouted into \(\mathcal I[Q]\) in the induced model or into
\(\mathcal I^\circ[Q,R_{\mathrm{cap}}]\) in the certified model. Every
feasible retained witness lifts to the original instance. The value and
feasibility conclusions of Corollary 4.4 hold under the same coverage
assumptions on the class.

\emph{Proof.} By condition 1 of Definition 4.2, write the witness as
\(T[\phi]\). Injectivity and exact use give \(|S|=|\phi(S)|\le m\).
Theorem 4.7 therefore supplies an injection \(\psi:S\to Q\) with
\((d,\psi(d))\in R_{\mathrm{cap}}\) for every \(d\in S\). These are true
incidences in the induced model and supply the required certified facts
in the certified model. Condition 2 gives a feasible retained witness
\(T[\psi]\) with the required value. Condition 3 lifts any feasible
retained witness back to the input. The forward implication uses only
the stated bound on witness size, so no rank guarantee for larger demand
sets is needed. \(\square\)

\phantomsection\label{cor:full-rank-capping}{} \textbf{Corollary 4.9}
(Capping can also give the full guarantee). Let
\(m_0:=\min\{|D|,|U|\}\). The certified capped relation from Theorem 4.7
with \(m=m_0\) preserves simultaneous realizability for every demand set
and therefore preserves the entire transversal-rank function. Its
construction uses \[
O\!\left(\gamma a\sqrt{b\min\{a,b\}}\right)
\subseteq O\!\left(\gamma a^{3/2}\sqrt b\right)
\] queries.

\emph{Proof.} Every simultaneously realizable demand set has size at
most \(m_0\). Even if only \(b\) is known, run Theorem 4.7 with cap
\(\min\{a,b\}\). If this exceeds \(m_0\), then \(m_0=|U|\), so either
cap keeps every neighbor of each demand. Equality of all rank values
follows because the rank of any \(S\subseteq D\) is the maximum
cardinality of a realizable subset of \(S\). \(\square\)

The full-rank case above is only one use of matching after capping. Even
when the cap loses some large matchable sets, the endpoint property
applies to the graph that remains.

\phantomsection\label{cor:compact-truncation}{} \textbf{Corollary 4.10}
(Compact representatives at every truncation level). Under the
hypotheses of \hyperref[thm:truncated-qrk]{Theorem 4.7}, let
\(F=(D,Q,R_{\mathrm{cap}})\) be the certified capped graph. Compute a
maximum matching \(M\) of \(F\) and set \[
Q^\star=V(M)\cap Q,\qquad
E^\star=R_{\mathrm{cap}}\cap(D\times Q^\star),\qquad
F^\star=(D,Q^\star,E^\star).
\] Then \(|Q^\star|=\nu(F)\le\min\{a,|U|\}\le\min\{a,b\}\) and
\(|E^\star|\le am\). For every \(S\subseteq D\), \[
r_{F^\star}(S)=r_F(S),\qquad
\min\{m,r_{F^\star}(S)\}=\min\{m,r_U(S)\}.
\] In particular, \(Q^\star\) is \(m\)-truncated for the original
interface, with every required realization available in \(E^\star\).
Under the witness hypotheses of Corollary 4.8, its preservation and
lifting conclusions hold for \(Q^\star,E^\star\) whenever Definition 4.2
applies to the restricted instance. The total construction cost remains
\(O(\gamma a\sqrt{mb})\) original-oracle queries with the same success
guarantee as Theorem 4.7.

\emph{Proof.} Condition on successful extraction in Theorem 4.7. Apply
the classical endpoint property \QRKcite[Theorem 2]{7}, stated in rank form
in \hyperref[thm:rank-preservation]{Theorem 5.13}, to \(F\). It gives
the first equality for every \(S\). The matching uses distinct endpoints
on both sides, giving the label bound. Restriction only deletes
incidences, so \(|E^\star|\le |R_{\mathrm{cap}}|\le am\).

Fix \(S\) and put \(t=\min\{m,r_U(S)\}\). A matching of size \(r_U(S)\)
on \(S\) in the original graph contains a submatching of size \(t\). Its
\(t\) demands are realizable in \(F\) by Theorem 4.7, so
\(r_{F^\star}(S)=r_F(S)\ge t\). Conversely, \(F^\star\) uses only
original incidences, so \(r_{F^\star}(S)\le r_U(S)\). This proves the
second equality, including \(m=0\). When \(|S|\le m\) and
\(r_U(S)=|S|\), the compressed graph therefore realizes all of \(S\).
For each witness covered by Corollary 4.8, use this injection in
condition 2 of Definition 4.2 and lift by condition 3. The matching and
restriction use only the stored lists and can be performed
deterministically with no further oracle calls. \(\square\)

\textbf{Which edges survive?} Keep all capped incidences on the chosen
labels. The proof of \hyperref[cor:truncated-preservation]{Corollary
4.8} uses realizability, so it applies to \(Q^\star,E^\star\) whenever
Definition 4.2 holds for this restriction.

\par

%% file: sections/05-building-blocks.tex
\subsection{5. Common Technical Building
Blocks}\label{sec:building-blocks}

\subsubsection{5.1 Rectangular quantum bipartite
matching}\label{sec:rect-bmm}

Lemmas 5.1 and 5.2 adapt the feasible-volume, budget-update and recovery
arguments of \QRKcite[Lemmas 2.3, 2.9 and 2.10]{3}. Lemma 5.3 counts fresh
probes across the loop. The weighted tree in Lemma 5.5 takes a different
approach, learning complete columns. Theorems 5.7 and 5.9 explain when
that extra information costs more.

Let \[
B=(L,Y,E),\qquad |L|=a,\qquad |Y|=b,
\] and write \[
\rho_B:=a+b,\qquad N_{\mathrm{pairs}}:=ab.
\] If \(ab=0\), return the empty matching without queries. In Lemmas
5.1--5.3 assume \(a,b\ge1\). For an integer \(F\), define the relaxed
vertex-cover feasibility polytope \[
\mathcal P_F^B
:=
\left\{
 x\in[0,1]^{L\cup Y}:
 \sum_{v\in L\cup Y}x_v\le F+\frac13,
 \quad
 x_u+x_v\ge1\ \text{for every }uv\in E
\right\}.
\]

\paragraph{The cutting-plane
algorithm}\label{the-cutting-plane-algorithm}

\phantomsection\label{lem:rect-volume}{} \textbf{Lemma 5.1} (Rectangular
feasible-volume bound). If \(\mathcal P_F^B\) is nonempty, then \[
\operatorname{vol}(\mathcal P_F^B)
\ge
\left(\frac{1}{10\rho_B}\right)^{\rho_B}.
\] In particular, the lower bound depends on the side sizes only through
\(\rho_B=a+b\).

\textbf{Intuition.} The next algorithm repeatedly shrinks a region. To
know when it may stop, it needs a lower bound on the volume of any
nonempty region. A single feasible point would give no such bound. The
extra \(1/3\) in the budget gives us room to move each coordinate of a
cover independently. We will use that room to fit a small box inside the
region.

\emph{Proof.} \textbf{Find a cover with room to spare.} Suppose
\(\mathcal P_F^B\) is nonempty. Some fractional cover then has weight at
most \(F+1/3\). By Section 3.3 the minimum fractional weight equals the
size of a minimum ordinary cover. This size is an integer, so it is at
most \(F\). Let \(x^\star\) be the zero-one vector of such a cover. We
used this equality for the cover problem before adding the budget
constraint.

\textbf{Allow each coordinate to move.} Put \(\eta=1/(10\rho_B)\). For
each vertex \(v\) choose \(x_v\) independently from the interval shown
below. \[
\begin{array}{c|c|c}
x_v^\star & \text{allowed values of }x_v & \text{interval length}\\ \hline
0 & [\eta,2\eta] & \eta\\
1 & [1-\eta,1] & \eta
\end{array}
\] Call the resulting box \(\mathcal B\). Both intervals lie in
\([0,1]\). Why raise the zeros a little? On an edge with endpoint values
\((1,0)\), lowering the one by \(\eta\) could break the edge constraint.
Raising the zero by at least \(\eta\) compensates for the entire loss.

\textbf{Check all constraints at once.} On every edge, at least one
endpoint was chosen in the cover. Its new value is at least \(1-\eta\).
The other endpoint has value at least \(\eta\), even if it too was
chosen. Thus every edge still has sum at least one. Each coordinate
increases by at most \(2\eta\), so even the largest possible total
satisfies \[
\sum_v x_v\le \sum_v x_v^\star+2\rho_B\eta
\le F+\frac15<F+\frac13.
\] Consequently the whole box lies inside \(\mathcal P_F^B\).
Multiplying its \(\rho_B\) side lengths gives \[
\operatorname{vol}(\mathcal P_F^B)\ge\operatorname{vol}(\mathcal B)
=\eta^{\rho_B}=(10\rho_B)^{-\rho_B}.
\] Only the number of coordinates enters this calculation. \(\square\)

\phantomsection\label{lem:rect-cutting-plane}{} \textbf{Lemma 5.2}
(Rectangular cutting-plane matching). There is a deterministic
cutting-plane procedure that outputs an actual maximum matching of \(B\)
after \(O(\rho_B\log(2+\rho_B))\) volume-reducing iterations. Every such
iteration either discovers one previously unknown edge constraint and
adds an edge cut, or performs an objective cut after the violating-edge
scan finds no edge; an objective-cut iteration discovers no new edge.

\textbf{Intuition.} How can we return a maximum matching without
learning every edge? A matching among the edges we have seen gives a
lower bound on the answer. A fractional cover that works for
\emph{every} edge, including those we have yet to discover, gives an
upper bound. If these bounds agree, the matching we already know is
optimal. We use the centroid to decide whether to learn another edge or
to try a smaller cover budget.

\emph{Proof.} \textbf{What we keep.} Fix all scan orders and
tie-breaking rules. Start with \(F=\rho_B\) and an empty set \(E'\) of
discovered edges. Write \(B'=(L,Y,E')\). The region we maintain is \[
K=\mathcal P_F^{B'}.
\] It contains the box constraints, the current budget and only the edge
constraints we have discovered. In particular,
\(\mathcal P_F^B\subseteq K\). A point of \(K\) may still violate an
undiscovered edge.

\textbf{When to stop.} Before computing a centroid, test whether \[
\operatorname{vol}(K)<(10\rho_B)^{-\rho_B}.
\] If so, stop. Lemma 5.1 applied to \(B'\) tells us that \(K\) is
empty. This is stronger than knowing that the full graph has no cover
within the budget. Even the edges we have already found rule it out.

Otherwise \(K\) has positive volume. Compute its centroid \(\bar x\).
These calculations use only recorded constraints. For instance, one can
check the dimension, assign zero volume to a lower-dimensional region,
and divide a full-dimensional region into simplices. Their volumes and
volume-weighted centroids give the volume and centroid of \(K\) exactly
because the constraints are rational. This may take considerable
computation, but it uses no graph queries.

\textbf{Which pairs to inspect.} A pair can violate its edge inequality
only if it belongs to \[
\operatorname{Viol}(\bar x)=\{(u,v)\in L\times Y:\bar x_u+\bar x_v<1\}.
\] Scan these pairs until the first present edge or until the list is
exhausted. The two outcomes lead to different cuts.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{An edge is found.} Its inequality fails at \(\bar x\), so the
  edge cannot already belong to \(E'\). Add it to \(E'\) and impose
  \(x_u+x_v\ge1\). This excludes the centroid and keeps every fractional
  cover of the full graph that meets the current budget.
\item
  \textbf{No edge is found.} Every actual edge satisfies its inequality
  at \(\bar x\). Thus \(\sigma=\sum_v\bar x_v\) is the weight of a
  fractional cover of the full graph. Every matching has integer size at
  most \(\sigma\), so \(\nu(B)\le\lfloor \sigma\rfloor\). Test whether a
  cover can be smaller by setting
  \(F_{\mathrm{new}}=\lfloor \sigma\rfloor-1\) and imposing
  \(\sum_v x_v\le F_{\mathrm{new}}+1/3\). This cut discovers no edge.
\end{enumerate}

For example, if \(\sigma=4.2\), the maximum matching has at most four
edges. The new budget tests whether a cover of size three is possible.
If the discovered edges alone rule out three, they already contain a
matching of size four.

\textbf{Why the number of cuts is small.} In the second case
\(\sigma\le F+1/3\) implies \(F_{\mathrm{new}}\le F-1\), and
\(F_{\mathrm{new}}+1/3<\sigma\). The new budget therefore replaces the
old one and excludes the centroid. In both cases we keep the earlier
edge constraints and return to the stopping test. There is no restart.

By Grünbaum's theorem \QRKcite{16}, either cut leaves at most a fixed
fraction \(q<1\) of the volume, independent of the dimension. The
initial volume is at most one. After \(j\) cuts, if we have not stopped,
Lemma 5.1 gives \[
(10\rho_B)^{-\rho_B}\le\operatorname{vol}(K)\le q^j,
\qquad
j\le\frac{\rho_B\log(10\rho_B)}{\log(1/q)}.
\] Including the last cut gives \(O(\rho_B\log(2+\rho_B))\) iterations
in total.

\textbf{Why the returned matching is maximum.} At least one budget
update must occur. Until then the all-ones vector satisfies every
discovered constraint at \(F=\rho_B\), so the stopping test cannot
succeed. Let \(F\) be the final budget.

\begin{itemize}
\tightlist
\item
  At the last budget update we set \(F=\lfloor \sigma\rfloor-1\) using a
  fractional cover of the full graph. Thus \(\nu(B)\le F+1\).
\item
  At termination \(K\) is empty. In particular, \(B'\) has no ordinary
  cover of size at most \(F\). By Kőnig's theorem \QRKcite{17},
  \(\nu(B')\ge F+1\).
\end{itemize}

Every discovered edge is a real edge, so the two bounds agree. \[
F+1\le\nu(B')\le\nu(B)\le F+1.
\] Compute the lexicographically first maximum matching of \(B'\) in our
fixed edge order. This uses no further graph queries and gives a maximum
matching of \(B\). If \(F=-1\), the same argument gives the empty
matching. \(\square\)

\phantomsection\label{lem:decision-tree-bmm}{} \textbf{Lemma 5.3}
(Low-mistake decision tree). The cutting-plane procedure of Lemma 5.2
can be implemented as a classical bit-query decision tree of depth at
most \(N_{\mathrm{pairs}}=ab\). With the guessing rule that every
queried adjacency bit is \(0\), the number of wrong guesses on every
root-to-leaf path is \(O(\rho_B\log(2+\rho_B))\).

\emph{Proof.} At a center \(\bar x\), scan the pairs in
\(\operatorname{Viol}(\bar x)\) in a fixed order, skipping every pair
whose adjacency bit is already known. Stop at the first present edge and
add its constraint. If the scan ends with no edge, perform the objective
update of Lemma 5.2.

A queried nonedge is known forever. A queried edge is immediately added
as the constraint \(x_u+x_v\ge1\), so every later center satisfies it
and that pair never again belongs to a violating set. Hence every
adjacency bit is queried at most once and the depth is at most \(ab\).

Let \(g\) denote the number of wrong ``nonedge'\,' guesses. A wrong
guess occurs exactly when an edge is discovered, and each such discovery
creates an edge-cut iteration. Lemma 5.2 bounds the total number of edge
and objective cuts by \(O(\rho_B\log(2+\rho_B))\), so
\(g=O(\rho_B\log(2+\rho_B))\). \(\square\)

\paragraph{Recovering a leaf and learning matched
columns}\label{recovering-a-leaf-and-learning-matched-columns}

\phantomsection\label{lem:weighted-tree}{} \textbf{Lemma 5.4}
(Reciprocal costs for leaf recovery \QRKcite{28}). Let a finite
deterministic binary query tree assign positive costs
\(c_{v,0},c_{v,1}\) to the two outcomes at each internal node \(v\),
with \(c_{v,0}c_{v,1}=1\). If every root-to-leaf path has total
traversed cost at most \(\Lambda\), the reached leaf can be output with
bounded error using \(O(\Lambda)\) quantum queries.

\textbf{Intuition.} A scan that stops at its first hit may see many
zeros but at most one hit. We would like to charge very little for a
zero, even if that makes the occasional one expensive. For a scan of
\(b\ge1\) positions, charge \(1/\sqrt b\) for a zero and \(\sqrt b\) for
a one. The zeros together cost at most \(\sqrt b\), and the single
possible hit costs at most another \(\sqrt b\). These charges are
accounting devices for the simulation theorem. A classical scan can
still inspect every position.

Why require the two costs to multiply to one? The simulation theorem
keeps two separate sums. At every visited node, one sum accounts for the
branch taken and the other accounts for the branch left unused.
Reciprocal costs let us bound both sums by the same path cost.

\emph{Proof.} \textbf{Translate the simulation theorem.} A tree with no
queries has a single known leaf. Otherwise assign a positive weight
\(W_e\) to every edge. For a root-to-leaf path \(P\), let \(\bar P\)
consist of the edges with exactly one endpoint on \(P\). Each visited
internal node has two children. One child lies on \(P\), and the edge to
the other child belongs to \(\bar P\). Thus there is exactly one unused
sibling edge for each step of \(P\).

Definition 1.5, Program 1 and Theorem 1.6 of \QRKcite{28} give the following
sufficient condition for recovering the leaf. If every path satisfies \[
\sum_{e\in P}\frac{1}{W_e}\le A,
\qquad
\sum_{e\in\bar P}W_e\le B,
\] then bounded-error leaf recovery costs \(O(\sqrt{AB})\) quantum
queries. It suffices to exhibit one choice of weights with small bounds.

\textbf{Choose weights before seeing the answers.} Give the edge for
outcome \(i\) at node \(v\) the weight \(W_{v,i}=1/c_{v,i}\). Suppose
the answer turns out to be \(i\). The two contributions at this node are
\[
\begin{aligned}
\text{taken edge:}\quad &1/W_{v,i}=c_{v,i},\\
\text{unused edge:}\quad &W_{v,1-i}=1/c_{v,1-i}=c_{v,i}.
\end{aligned}
\] The last equality is exactly where we use \(c_{v,0}c_{v,1}=1\). For
example, if the costs are \(1/3\) and \(3\), the weights are \(3\) and
\(1/3\). On answer zero, we pay \(1/3\) in each sum. On answer one, we
pay \(3\) in each.

\textbf{Sum along the path.} For every \(P\), both sums equal the total
cost of the answers actually encountered on \(P\). By hypothesis this is
at most \(\Lambda\). Taking \(A=B=\Lambda\) gives
\(O(\sqrt{\Lambda^2})=O(\Lambda)\) queries. Once we know the leaf, any
output recorded there can be read without another input query.
\(\square\)

\hyperref[app:alternatives]{Appendix D} gives an alternative proof using
the general adversary bound.

\phantomsection\label{lem:weighted-columns}{} \textbf{Lemma 5.5}
(Maximum matching with selected columns). Fix the orientation \(|L|=a\),
\(|Y|=b\). Put \(s=\min\{a,b\}\). A bounded-error algorithm outputs a
maximum matching \(M\) and the complete adjacency columns of every
vertex in \(P=V(M)\cap Y\) using \(O(\sqrt{abs}+as)\) queries.

\emph{Proof.} Empty sides require no queries. For positive side sizes,
fix the order of every scan and all path choices. We construct a
deterministic tree with all previous answers cached. Initially \(P\) and
\(M\) are empty. At the start of every iteration all columns of \(P\)
are known, and \(M\) has right endpoints exactly \(P\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Starting at all unmatched left vertices, follow nonmatching edges from
  left to right and matching edges back in the known graph on \(L,P\).
  Record the reachable left set \(Z\), including the roots, and a simple
  alternating path to each reached vertex.
\item
  Scan \(Z\times(Y\setminus P)\) for a present edge, skipping known
  zeros. If the scan ends without a hit, return \(M\), \(P\) and the
  known columns of \(P\).
\item
  On the first hit \(uv\) with \(u\in Z\), append \(uv\) to the path to
  \(u\). Read the unknown entries of column \(v\), add \(v\) to \(P\),
  flip the edges on the augmented path and repeat.
\end{enumerate}

The new right vertex is unmatched and lies outside the previous path.
Flipping keeps every old matched right vertex matched and matches \(v\).
This proves the invariant. A positive scan answer always moves its
column into \(P\), so every previously queried pair still eligible for
scanning is a known zero. At termination any augmenting path in the full
graph would start at an unmatched left vertex and end at an unmatched
right vertex. All internal right vertices would be in \(P\), placing the
last left vertex in \(Z\). The last edge would contradict the failed
scan. Thus \(M\) is maximum, since the symmetric difference with any
larger matching would contain such a path.

Assign costs before observing each answer.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Query type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cost on 0
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cost on 1
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Counts on any path
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Scan outside \(P\) & \(1/\sqrt b\) & \(\sqrt b\) & At most \(ab\) zeros
and \(s\) ones \\
Complete a selected column & \(1\) & \(1\) & At most \(as\) answers in
total \\
\end{longtable}

Each hit increases the matching size by one, so there are at most \(s\)
hits. Each acquired column has at most \(a\) entries, and caching
prevents repeat queries. The total path cost is at most \[
ab/\sqrt b+s\sqrt b+as=(a+s)\sqrt b+as\le 2a\sqrt b+a^2.
\] For \(a\le b\) the bound on the left is \(2a\sqrt b+a^2\). For
\(a>b\) it is at most \(3ab\) because \(s=b\ge1\). These are
\(O(\sqrt{abs}+as)\) in their respective ranges.
\hyperref[lem:weighted-tree]{Lemma 5.4} recovers the leaf, which
determines all matching edges and every entry of each selected column.
Decoding this single leaf requires no additional queries. \(\square\)

\phantomsection\label{thm:rect-bmm}{} \textbf{Theorem 5.6} (Rectangular
Quantum Bipartite Matching). Let \(B=(L,Y,E)\) be given by an adjacency
oracle, with \(|L|=a\) and \(|Y|=b\). Put \[
s:=\min\{a,b\},\qquad t:=\max\{a,b\}.
\] There is a bounded-error quantum algorithm that outputs an actual
maximum-cardinality matching using \[
\boxed{
O\!\left(
\min\left\{
\sqrt{ab(a+b)\log(2+a+b)},\;s\sqrt{t}+s^2
\right\}
\right)
}
\] adjacency queries.

\emph{Proof.} If \(ab=0\), the empty matching is maximum.

\textbf{Cutting-plane route.} By Lemma 5.3, the classical decision tree
has depth \(T_{\mathrm{DT}}\le ab\) and at most
\(g=O((a+b)\log(2+a+b))\) wrong guesses. By Lemma 5.4 and the reciprocal
charges in Section 3.3 we recover its leaf in
\(O(\sqrt{T_{\mathrm{DT}}g})\) queries, namely \[
O\!\left(\sqrt{ab(a+b)\log(2+a+b)}\right).
\] The simulated tree outputs the maximum matching certified by Lemma
5.2.

\textbf{Weighted route.} Orient the smaller side as the rows and apply
\hyperref[lem:weighted-columns]{Lemma 5.5}. This gives
\(O(s\sqrt{t}+s^2)\) queries. Restore the original labels after any
transposition. Choose the cheaper bound using the known side sizes. Only
the weighted route here guarantees complete matched columns in its
chosen orientation. \(\square\)

\paragraph{Matching thresholds and the cost of complete
columns}\label{matching-thresholds-and-the-cost-of-complete-columns}

Write \(s=\min\{a,b\}\) and \(t=\max\{a,b\}\). First consider a target
\(k\). A search algorithm must return \(k\) disjoint edges or report
\textbf{NO} if no such matching exists. Later we ask what changes when
it must also return all entries of the matched columns. Throughout, one
query reads one adjacency bit and the entire answer must be correct with
probability at least \(2/3\).

\phantomsection\label{thm:rect-target}{} \textbf{Theorem 5.7}
(Rectangular matching at a given target). For \(1\le k\le s\le t\),
deciding whether \(\nu(G)\ge k\) requires \(\Omega(\sqrt{stk})\)
queries. A bounded-error algorithm returns a matching of size
\(\min\{k,\nu(G)\}\) using \(O(\sqrt{stk}+k^2)\) queries. Thus decision
and search both cost \(\Theta(\sqrt{stk})\) when \(st\ge k^3\).

\emph{Proof.} \textbf{Lower bound.} We use the following special case of
Ambainis's adversary theorem \QRKcite[Theorem 2]{33}. Relate negative inputs
to positive inputs by changing one bit. If each negative input in the
chosen family has at least \(m\) neighbors and each positive input in
the other family has at least \(m'\) neighbors, the lower bound is
\(\Omega(\sqrt{mm'})\). Indeed, for either endpoint and any specified
bit there is at most one neighbor differing there.

Applying the single-edge argument of \QRKcite[proof of Theorem 1.6]{19}
directly to matchings of sizes \(k-1\) and \(k\) in this rectangle gives
only \(\Omega(\sqrt{k(s-k+1)(t-k+1)})\). This becomes weak near \(k=s\).
The following two constructions cover the complete range.

\textbf{Case 1. The larger side has at least \(2k\) vertices.} Put
\(r=\lceil k/2\rceil\). Reserve \(k-r\) columns adjacent to every row.
The remaining \(u=t-k+r\) columns form the variable part. In the
\(s\times u\) variable part the entire edge set is a matching of size
\(r-1\) or \(r\). Relate two inputs if one is obtained from the other by
adding a single variable edge. Fixed columns are identical on all
inputs.

For a variable matching of size \(j\in\{r-1,r\}\) the full optimum is
exactly \(j+k-r\). At most \(k-r\) additional edges can use the
universal columns. Conversely, after taking the \(j\) variable edges
there remain \(s-j\ge k-r\) free rows to match to those columns. Thus
the two families have full optimum \(k-1\) and \(k\).

An input with \(r-1\) variable edges has \(s-r+1\) unused rows and
\(u-r+1=t-k+1\) unused variable columns. An input with \(r\) variable
edges allows any one of them to be removed. Thus the relation degrees
are \((s-r+1)(t-k+1)\) and \(r\), with at most one neighbor differing at
any given coordinate in either direction. Coordinates in fixed columns
contribute zero. Since \[
r\ge k/2,\qquad s-r+1\ge s/2,\qquad t-k+1\ge t/2,
\] the product of degrees is at least \(stk/8\). Ambainis's bound gives
the claim. This argument applies directly to the full input strings and
requires no assumption of free controlled queries.

\textbf{Case 2. The larger side has fewer than \(2k\) vertices.} Embed
an arbitrary \(k\times k\) balanced graph in the first \(k\) rows and
columns. Make all remaining vertices isolated. Reaching \(k\) is exactly
perfect matching in the balanced block. Zhang \QRKcite[Theorem 4]{34} gives
\(\Omega(k^{3/2})\) queries. Because \(s\le t<2k\), we have
\(\sqrt{stk}<2k^{3/2}\). The finitely many small block sizes are covered
by nonconstancy of the decision function.

The padding uses the routing rule of Section 3.1 with zero on all
addresses outside the original block. Each query costs at most one input
query.

\textbf{Upper bound.} We specialize the candidate paths and decreasing
potential of Terao and Mori \QRKcite[Section 5.1, Algorithms 5 and 6]{19}.
Their general-graph procedure must check whether two endpoints compete
for the same free neighbor. In a bipartite graph the two ends of a
candidate path lie on opposite sides, so their free neighbors are
automatically distinct. This removes the need to record unique
neighbors. We use exact deterministic scans inside one weighted tree
\QRKcite{28}.

\textbf{Starting matching.} Fix all scan orders and path choices and
cache every answer. Call a vertex free if it is unmatched. Scan all
row-column pairs in order, skipping any pair with a matched endpoint.
Add every edge found, stopping immediately at size \(k\). Otherwise the
resulting matching is maximal, since any edge between two still free
vertices would have been scanned. Let \(g\) be its size. Initially mark
all \(2g\) matched vertices as possible endpoints.

\textbf{Finding an augmentation.} While \(|M|<k\), learn every still
unknown entry between the matched rows and matched columns. Find a
simple alternating path in this known graph that starts and ends with a
matching edge and has both endpoints marked. A single matching edge
qualifies. Such a path is a candidate. If none exists, return \(M\).

Orient a candidate from its row endpoint to its column endpoint. Scan
the free columns for a neighbor of the first endpoint. If one is found,
scan the free rows for a neighbor of the second. Stop each scan at its
first hit, using cached answers whenever available.

\begin{itemize}
\tightlist
\item
  If a scan fails, unmark its endpoint permanently and start another
  iteration.
\item
  If both succeed, append the two free neighbors at the respective ends.
  Flip matching membership along this augmenting path. Leave the marks
  on previously matched vertices unchanged and leave the two newly
  matched vertices unmarked. Return \(M\) immediately if its size
  reaches \(k\).
\end{itemize}

\textbf{Why exhaustion is safe.} Every previously matched vertex stays
matched. Hence the free sets only shrink and there is never an edge
between two free vertices. A failed scan therefore excludes its endpoint
permanently. A newly matched vertex also has no remaining free neighbor,
since it was itself free just before augmentation. Thus every matched
vertex with a free neighbor is marked. An augmenting path would have at
least three edges. Deleting its two free ends would leave a candidate
entirely inside the known graph. If there is no candidate, no augmenting
path exists and \(M\) is maximum. Keeping this matching on exhaustion
gives the stronger output stated above, as in \QRKcite[Section 5.2]{19}.

\textbf{Query accounting.} Let \(h\) count the marked vertices. The
potential \(k-|M|+h\) starts at \(k+g\) and decreases by one per
candidate attempt. More precisely, there are at most \(2g\) failures and
\(k-g\) augmentations. A failed attempt can still find a first neighbor,
so we count one possible hit for it. Including the greedy scan, the
number of fresh positive scan answers is at most \[
g+2g+2(k-g)=2k+g\le3k.
\] There are at most \(st\) fresh negative scan answers. Reading entries
between matched vertices is charged separately. The matched sets are
nested, and these reads occur only below size \(k\). Thus at most
\((k-1)^2\) distinct entries are read this way, even if the final
augmentation reaches \(k\).

Give scan answers zero and one costs \(\sqrt{k/(st)}\) and
\(\sqrt{st/k}\) respectively. Charge one for either answer between
matched vertices. The path cost is at most \[
st\sqrt{\frac{k}{st}}+3k\sqrt{\frac{st}{k}}+(k-1)^2
=4\sqrt{stk}+(k-1)^2.
\] Lemma 5.4 recovers the leaf with bounded error. Comparing its
matching size to \(k\) solves the threshold problem. When \(st\ge k^3\),
the term \(k^2\) is at most \(\sqrt{stk}\). \(\square\)

For a balanced \(n\times n\) input this proves optimality through
\(k\le n^{2/3}\), consistent with the general-graph range of \QRKcite{19}.
The rectangular estimate keeps the product of the side sizes in the scan
cost. For example, take \(k=m^4\), \(s=m^5\) and \(t=m^7\). The
expression from direct substitution in \QRKcite[Theorem 1.5]{19} has order
\(m^9\), while the adapted tree attains the lower bound of order
\(m^8\). At \(k=s\) the returned matching is always maximum, including
when its size is below \(s\).

\phantomsection\label{cor:rect-opt}{} \textbf{Corollary 5.8} (Maximum
matching). For \(1\le s\le t\), computing \(\nu(G)\) or outputting a
maximum matching requires \(\Omega(s\sqrt t)\) queries. Both tasks cost
\(\Theta(s\sqrt t)\) when \(t\ge s^2\). For \(s=t=n\ge2\) the lower and
upper bounds are \(\Omega(n^{3/2})\) and \(O(n^{3/2}\sqrt{\log n})\)
respectively.

\emph{Proof.} Either output decides whether all \(s\) vertices on the
smaller side can be matched, so apply Theorem 5.7 with \(k=s\). For the
upper bounds use the weighted branch of Theorem 5.6 when
\(s^2\le s\sqrt t\), and its cutting-plane branch in the balanced case.
The balanced lower bound is Zhang's perfect-matching bound \QRKcite[Theorem 4]{34}. \(\square\)

\phantomsection\label{thm:rect-columns}{} \textbf{Theorem 5.9} (Matching
with complete columns). Fix \(a\) rows and \(b\) columns, and let
\(s=\min\{a,b\}\ge1\). Returning a maximum matching and the complete
adjacency columns of its right endpoints costs \[
\Theta(\sqrt{abs}+as).
\] More generally, for \(1\le k\le s\), returning \(k\) disjoint edges
and their complete columns, or \textbf{NO} if impossible, costs
\(\Theta(\sqrt{abk}+ak)\). The same bound holds if a smaller maximum
matching and its columns are required on negative instances.

\emph{Proof.} \textbf{Upper bounds.} Lemma 5.5 gives the
maximum-matching bound. For a target \(k\), keep the specified
orientation. Stop the column procedure of Lemma 5.5 at size \(k\) or
exhaustion. Give its scan answers zero and one respective costs
\(\sqrt{k/(ab)}\) and \(\sqrt{ab/k}\). Even on the last hit, finish
reading the column. At most \(ab\) fresh zeros and \(k\) hits cost at
most \(2\sqrt{abk}\) together. Completing columns adds at most \(ak\).
If a scan fails earlier, the current matching is maximum and all its
columns are known. The same leaf therefore supports either convention.

Alternatively, complete the final columns after the candidate-path
procedure. This costs at most \(ak\) extra queries and \(k^2\le ak\), so
it gives the same asymptotic upper bound. The direct column procedure
maintains these entries throughout and needs no candidate-path search.

\textbf{Lower bounds.} Checking for \textbf{NO} or counting the returned
edges decides the threshold. This costs \(\Omega(\sqrt{abk})\) by
Theorem 5.7. For a maximum matching take \(k=s\).

To see why the column term is necessary, make all columns after the
first \(k\) zero and set \((i,i)\) to one for \(1\le i\le k\). Leave the
other \(N_{\rm col}=(a-1)k\) entries of the first \(k\) columns
arbitrary. The diagonal supplies a known maximum matching. Every
matching of size \(k\) must use exactly these columns. Thus even an
algorithm free to choose its matching must reveal the same
\(N_{\rm col}\) bits.

Their parity can be computed from any correct output without further
queries. For \(N_{\rm col}>0\) each even assignment has \(N_{\rm col}\)
odd neighbors obtained by flipping one free bit and conversely. The same
adversary argument gives \(\Omega(N_{\rm col})\), in agreement with the
parity bound \QRKcite{26}, \QRKcite{38}. For \(a\ge2\) this is \(\Omega(ak)\).
When \(a=1\), the search term already covers \(ak=1\). The worst-case
cost is at least the larger of the bounds from the two families, and the
maximum of two nonnegative numbers is at least half their sum.
\(\square\)

For \(a\le b\), Theorem 5.9 gives \(\Theta(a\sqrt b+a^2)\) for maximum
matching with columns. For \(a>b\) it gives \(\Theta(ab)\).
Transposition changes which vectors must be reported. On the diagonal
family even the correct column labels are known in advance, so the
parity argument says nothing about the cost of returning labels alone.

\phantomsection\label{rem:qrk-error-composition}{} \textbf{Remark 5.10}
(Output and error). Vote on complete leaf identifiers when repeating a
deterministic tree. For maximum matching, keep the largest verified
matching across trials. For threshold search, verify the requested
edges.

Check lengths, label ranges, side memberships and distinctness before
any verification queries. Enforce all query budgets even on erroneous
branches. Section 6 permits at most \(2k-2\) core vertices, at most as
many distinct outside labels and at most \(\lfloor n'/2\rfloor\)
residual edges in a proposed matching.

\phantomsection\label{rem:rect-attribution}{} \textbf{Remark 5.11}
(Comparison of the constructions). For \(a=b=n\), cutting planes give
\(O(n^{3/2}\sqrt{\log n})\) and the weighted tree gives \(O(n^2)\). For
\(a=1,b=n\) the weighted tree gives \(O(\sqrt n)\). For \(1\le s\le t\),
\[
s\sqrt t+s^2\le 2s^{3/2}\sqrt t.
\] The right-hand side is twice the full-capping scale obtained by
applying Corollary 4.9 to the smaller side and solving the certified
graph classically. Thus full capping need not appear separately in
Theorem 5.6. For \(t\ge s^2\) the weighted bound simplifies to
\(O(s\sqrt t)\). Capping remains useful for the truncated guarantees of
Section 8.

\subsubsection{5.2 Transversal-rank
preservation}\label{transversal-rank-preservation}

We use the simultaneous-saturation theorem \QRKcite{2}. See \QRKcite{6} for its
matroid generalization.

\phantomsection\label{thm:md}{} \textbf{Theorem 5.12}
(Mendelsohn--Dulmage simultaneous saturation). Let \(B=(L,Y,E)\) be
bipartite. Suppose \(S_L\subseteq L\) can be saturated by some matching,
and \(S_Y\subseteq Y\) can be saturated by some matching. Then there
exists a matching that simultaneously saturates \(S_L\cup S_Y\).

The following rank form of \QRKcite[Theorem 2]{7} explains where maximum
cardinality enters the proof.

\phantomsection\label{thm:rank-preservation}{} \textbf{Theorem 5.13}
(Maximum-matching representatives preserve all transversal ranks). Let
\(B=(D,U,E)\) be any bipartite graph. Let \(M\) be a maximum matching
and define \(Q:=V(M)\cap U\). Then for every \(S\subseteq D\), \[
r_{B[D,Q]}(S)=r_{B[D,U]}(S).
\]

\emph{Proof.} Choose a largest matchable \(W\subseteq S\), so
\(|W|=r_{B[D,U]}(S)\). We know separately how to saturate \(W\) and how
to saturate \(Q\) (using \(M\)). \hyperref[thm:md]{Theorem 5.12} gives
one matching saturating both. Saturating \(Q\) already uses
\(|Q|=\nu(B)\) edges, leaving no edge available for any other right
endpoint. Thus every vertex of \(W\) is matched into \(Q\). This proves
\(r_{B[D,Q]}(S)\ge |W|\), and restricting candidates cannot increase
rank. \(\square\)

\phantomsection\label{cor:sim-replacement}{} \textbf{Corollary 5.14}
(Simultaneous representative replacement \QRKcite[Theorem 2]{7}). Let \(Q\)
be the candidate endpoints of a maximum matching in \(B=(D,U,E)\). If a
set of demands \(S\subseteq D\) can be assigned injectively to
candidates in \(U\), then it can be assigned injectively to candidates
in \(Q\).

\emph{Proof.} Apply \hyperref[thm:rank-preservation]{Theorem 5.13} with
\(r_{B[D,U]}(S)=|S|\). \(\square\)

Sections 6 and 7 use these two formulations differently. Matching
reroutes the outside endpoints of an actual witness by Corollary 5.14.
Vertex Cover compares the ranks of independent core subsets by Theorem
5.13.

\par

%% file: sections/06-matching.tex
\subsection{\texorpdfstring{6.
\(k\)-Matching}{6. k-Matching}}\label{sec:k-matching}

We seek \(k\) disjoint edges in \(G\) or a report that none exist.

\subsubsection{6.1 The core and its
demands}\label{the-core-and-its-demands}

For \(k=0\) return the empty matching. For \(k>\lfloor n/2\rfloor\)
return \textbf{NO}. Otherwise scan the \(N_{\rm edge}=\binom n2\)
unordered pairs in a fixed order. Skip pairs with an already matched
endpoint. Add each present edge that is queried to \(M\), initially
empty, and stop if \(|M|=k\). If the scan finishes earlier, no two
unmatched vertices are adjacent. Indeed, such a pair would have been
eligible throughout the scan. Thus \(M\) is maximal. Set \[
C:=V(M),\qquad U:=V(G)\setminus C.
\] Then \(|C|\le2k-2\) and \(U\) is independent. This greedy procedure
serves the purpose of \QRKcite[Lemma 3.1]{19}. Here it is the first part of
a single deterministic tree. Charge \(\sqrt{k/N_{\rm edge}}\) on zero
and \(\sqrt{N_{\rm edge}/k}\) on one. There are at most \(N_{\rm edge}\)
zeros and \(k\) ones, so this part costs at most
\(2\sqrt{N_{\rm edge} k}\) on every path. Every queried one lies inside
\(C\), so any cached cross answer is zero.

Each core vertex may need an outside partner. Set \(D=C\) and
\(R(c,u)=A_G(c,u)\), so the demand graph is \(B_\times=G[C,U]\).

\subsubsection{6.2 Representatives and the residual
oracle}\label{representatives-and-the-residual-oracle}

\phantomsection\label{cor:matching-generic-instantiation}{}
\textbf{Corollary 6.1} (Matching instantiation). The Matching demand
system satisfies Definition 4.2 in the induced model. Using all \(n\)
vertex labels as a padded candidate universe, a transversal-complete set
\(Q\subseteq U\) with \(|Q|\le|C|\) can be constructed using \[
O\!\left(
\min\left\{
n\sqrt{k\log(2+n)},\;k\sqrt n+k^2
\right\}
\right)
\] queries.

\emph{Proof.} Keep the edges of a matching inside \(C\) fixed. Since
\(U\) is independent, every outside vertex used is the endpoint of
exactly one cross edge. The corresponding core endpoints are distinct
demands. Any injective reassignment to their neighbors gives the same
number of disjoint edges in the induced graph, and these edges lift
unchanged. This verifies Definition 4.2.

Pad the candidate side to all \(n\) vertex labels as in
\hyperref[rem:qrk-padding]{Remark 4.5}, declaring labels in \(C\)
isolated. A demand query uses one graph-oracle query. Apply
\hyperref[thm:generic-qrk]{Theorem 4.3} with \(a=|C|=O(k)\) and \(b=n\).
Since \(|C|\le n\), the two full-rank extraction routes give the
displayed minimum. \(\square\)

For \(G'=G[C\cup Q]\), \hyperref[cor:full-rank-preservation]{Corollary
4.4} and inclusion give \(\nu(G')=\nu(G)\). Store the
\(n'=|C|+|Q|\le2|C|<4k\) original labels \(v_i\). A residual query
\(A_{G'}(i,j)=A_G(v_i,v_j)\) costs one input query. If \(n'<2k\), this
trial returns no witness because \(\nu(G)=\nu(G')\le n'/2<k\). Otherwise
Kimmel and Witter \QRKcite{5} find a maximum matching with
\(O((n')^{7/4})=O(k^{7/4})\) queries.

\subsubsection{6.3 Query complexity}\label{query-complexity}

\phantomsection\label{thm:k-matching}{} \textbf{Theorem 6.2} (QRK
\(k\)-Matching). For \(1\le k\le\lfloor n/2\rfloor\), a quantum
algorithm finds \(k\) pairwise disjoint edges or reports \textbf{NO}
using \[
\boxed{O\!\left(n\sqrt k+k^{7/4}+\min\{k^2,\,n\sqrt{k\log(2+n)}\}\right)}.
\] Every returned matching is valid. If a matching of size \(k\) exists,
the algorithm returns one with probability at least \(2/3\).

\emph{Proof.} \textbf{One tree for the reduction.} Fix all choices of
order and tie-breaking. Start with Section 6.1. If the scan reaches
\(k\), its leaf already specifies a witness. Otherwise continue at that
node with representative extraction on \(C\times U\). An empty side
needs no queries. Write \(a=|C|\), \(b=|U|\) and \(L=\log(2+n)\). Reuse
cached answers, and choose the extraction method using only \(n,k\).

\begin{itemize}
\tightlist
\item
  If \(k^2\le n\sqrt{kL}\), use the weighted tree of Lemma 5.5 with
  \(C\) as rows. Its path cost is at most
  \(2a\sqrt b+a^2=O(k\sqrt n+k^2)\). The matched outside labels suffice.
\item
  Otherwise use the cached cutting-plane tree of Lemma 5.3. It asks at
  most \(ab\le2kn\) fresh questions and receives at most
  \(O((a+b)\log(2+a+b))=O(nL)\) positive answers. Charge \(\sqrt{L/k}\)
  for zero and \(\sqrt{k/L}\) for one. The path cost is
  \(O(n\sqrt{kL})\).
\end{itemize}

In either case the right endpoints of a maximum cross matching give the
set \(Q\) of Corollary 6.1. The costs are reciprocal at every node.
Since \(k\sqrt n\le n\sqrt k\), adding the initial scan gives a path
bound of \[
O\!\left(n\sqrt k+\min\{k^2,n\sqrt{kL}\}\right).
\] Apply Lemma 5.4 once to the combined tree. With probability at least
\(2/3\) the correct leaf supplies either the early witness or the
retained labels. No separate test of maximality is needed.

\textbf{Solving and verifying.} On a correct continuing leaf, Section
6.2 gives \(\nu(G')=\nu(G)\). With fresh randomness the residual
algorithm returns a maximum matching with conditional probability at
least \(2/3\). From either source of a proposed witness, take \(k\)
disjoint edges if available, check the labels as in Remark 5.10 and
verify all \(k\) edges in \(G\) before returning them. Discard the trial
if any check fails or no witness is proposed. Verification costs
\(O(k)\) queries and the residual cost is \(O(k^{7/4})\), even for an
incorrect leaf that passes the size checks.

On a positive instance a trial succeeds with probability at least
\((2/3)^2=4/9\), including the possibility of early success. Run up to
three independent trials, returning the first verified witness and
otherwise \textbf{NO}. The failure probability is at most
\((5/9)^3<1/3\). On a negative instance no witness can pass
verification. Constant repetition preserves the stated bound.
\(\square\)

\phantomsection\label{cor:k-matching-range}{} \textbf{Corollary 6.3}
(Optimality ranges). For \(1\le k\le\lfloor n/2\rfloor\), search costs
\(\Theta(n\sqrt k)\) when \(k=O(n^{2/3})\). For \(k\le n^{4/5}\) it
costs at most \(O(n\sqrt{k\log(2+n)})\), within a factor
\(O(\sqrt{\log(2+n)})\) of the lower bound.

\emph{Proof.} The decision lower bound \(\Omega(n\sqrt k)\) of \QRKcite[Theorem 1.6]{19} applies to search. For \(k=O(n^{2/3})\), both
\(k^{7/4}\le k^2\) and \(k^2=O(n\sqrt k)\). For \(k\le n^{4/5}\) we have
\(k^{7/4}\le n\sqrt k\). Bound the minimum in Theorem 6.2 by its second
term in this latter range. \(\square\)

\phantomsection\label{rem:matching-strict-comparison}{} \textbf{Remark
6.4} (Comparison with Terao and Mori). Compared with the Terao--Mori
expression \(O(n\sqrt k+k^2)\), the cutting-plane estimate from Theorem
6.2 \[
O\!\left(n\sqrt{k\log n}+k^{7/4}\right)
\] is strictly asymptotically smaller whenever \[
n^{2/3}\log^{1/3}n=o(k).
\]

\par

%% file: sections/07-vertex-cover.tex
\subsection{\texorpdfstring{7.
\(k\)-Vertex-Cover}{7. k-Vertex-Cover}}\label{sec:k-vc}

The two matchings used in crown reduction \QRKcite{27} also give a small
induced graph with the original minimum-cover value. We first prove this
equality and then show how to choose a minimum cover that covers the
discarded edges as well.

Throughout this section, \(W\) denotes a subset of the core \(C\); we
reserve \(X\) for supplied vertex covers elsewhere in the paper.

\subsubsection{7.1 Small maximal-matching
core}\label{small-maximal-matching-core}

Scan unordered vertex pairs in a fixed order, skipping pairs with a
matched endpoint. Add every present edge found to a greedy matching.
Stop and return \textbf{NO} if the matching reaches \(k+1\) edges. This
is the threshold task of \QRKcite[Lemma 3.1]{19} with argument \(k\). We use
the deterministic scan so that the entire algorithm can be simulated as
one tree.

Otherwise we obtain a maximal matching \(M\) with \(|M|\le k.\) Set
\(C:=V(M),\qquad U:=V(G)\setminus C.\) Then \(|C|\le2k\) and \(U\) is
independent. Again define the bipartite cross graph
\(B_\times:=G[C,U].\)

\subsubsection{7.2 Representative
extraction}\label{representative-extraction}

Apply \hyperref[lem:weighted-columns]{Lemma 5.5} with rows \(C\) and
columns \(U\), even if \(|C|>|U|\). Earlier positive answers lie inside
\(C\), so cached cross answers are zeros. The path cost is at most
\(2|C|\sqrt{|U|}+|C|^2\le4k\sqrt n+4k^2\). Empty sides cost nothing.

Maximality gives only \(\nu(G)\le2|M|\le2k\). If the maximum cross
matching \(M_\times\) has more than \(k\) edges, reject. Otherwise
retain \(Q=V(M_\times)\cap U\) with its complete columns. Then
\(|C\cup Q|\le3k\). The next arguments apply to any cover \(C\) with
these representatives.

\subsubsection{7.3 A vertex-cover
identity}\label{a-vertex-cover-identity}

Omitting a core set \(W\) forces \textbf{every} outside neighbor of
\(W\) into the cover. An injection as in Definition 4.2 cannot express
this requirement. We show that after optimizing over \(W\), matching
ranks suffice.

\phantomsection\label{lem:vc-neighborhood}{} \textbf{Lemma 7.1.} Let
\(C\) be a vertex cover of \(G\), let \(U=V(G)\setminus C\), and let
\(B_\times=G[C,U]\). Then \[
\tau(G)=|C|-\max_{W\in\mathcal I(G[C])}\left(|W|-|N_{B_\times}(W)|\right),
\] where \(\mathcal I(G[C])\) is the family of independent sets of
\(G[C]\).

\emph{Proof.} If a cover omits exactly \(W\) from \(C\), then \(W\) is
independent and every outside neighbor of \(W\) is forced. Conversely,
for any independent \(W\), the set
\((C\setminus W)\cup N_{B_\times}(W)\) covers all core and cross edges.
There are no edges in \(U\). Omitting \(W\) therefore saves exactly
\(|W|-|N_{B_\times}(W)|\) vertices relative to \(C\) when the outside
choice is minimal. Maximize this saving. \(\square\)

\phantomsection\label{lem:hall-defect}{} \textbf{Lemma 7.2.} For every
\(W\subseteq C\), \[
|W|-r_{B_\times}(W)=\max_{Y\subseteq W}\left(|Y|-|N_{B_\times}(Y)|\right).
\]

\emph{Proof.} Apply the deficiency form of Hall's theorem \QRKcite[Ch.
1]{17} from Section 3.2 to \(B_\times[W,U]\). Its maximum matching has
size \(r_{B_\times}(W)\). \(\square\)

\phantomsection\label{lem:vc-rank-identity}{} \textbf{Lemma 7.3.} Let
\(C\) be a vertex cover of \(G\), let \(U=V(G)\setminus C\), and let
\(B_\times=G[C,U]\). Then \[
\tau(G)=|C|-\max_{W\in\mathcal I(G[C])}\left(|W|-r_{B_\times}(W)\right).
\]

\emph{Proof.} By Lemma 7.2 the maximum deficiency over independent \(W\)
maximizes \(|Y|-|N_{B_\times}(Y)|\) over all \(Y\subseteq W\) for such
\(W\). These \(Y\) are precisely the independent sets, since
independence passes to subsets and we may choose \(W=Y\). Apply Lemma
7.1. \(\square\)

\subsubsection{7.4 Exact preservation of Vertex
Cover}\label{exact-preservation-of-vertex-cover}

Define \(G':=G[C\cup Q],\qquad B'_\times:=G[C,Q].\)

\phantomsection\label{thm:vc-preservation}{} \textbf{Theorem 7.4} (Exact
Vertex-Cover preservation). Let \(C\) be a vertex cover of \(G\), let
\(U=V(G)\setminus C\), let \(M_\times\) be a maximum matching of
\(B_\times=G[C,U]\), and let \(Q=V(M_\times)\cap U\). For
\(G':=G[C\cup Q]\), we have \[
\tau(G')=\tau(G).
\]

\emph{Proof.} The independent subsets of \(C\) are unchanged because
\(G[C]\) is unchanged. Their cross ranks agree by
\hyperref[thm:rank-preservation]{Theorem 5.13}. Lemma 7.3 therefore has
the same value on both graphs. \(\square\)

\textbf{Connection with classical crown reduction.} Both lifting methods
use the hypothesis \[
\nu(B'_\times)=\nu(B_\times).
\] Equivalently, \(Q\) contains the outside endpoints of some maximum
cross matching. Indeed, take a maximum matching in \(B'_\times\) for one
direction and restrict attention to the given matching for the other. By
\hyperref[thm:rank-preservation]{Theorem 5.13} and monotonicity this is
also equivalent to preserving every rank on subsets of \(C\). The
converse follows by taking the subset \(C\) itself.

Fix such a matching. As in the crown construction \QRKcite{27}, start at
every vertex of \(U\setminus Q\) in the full cross graph. Follow
unmatched edges toward \(C\) and matched edges back toward \(U\). Denote
the reached outside vertices by \(J\) and the reached core vertices by
\(H\). Every neighbor of a vertex in \(J\) is reached, since a matched
edge at a reached outside vertex was used to enter it. Hence
\(N_G(J)=H\). Each vertex of \(H\) is matched, since otherwise the
search would give an augmenting path. Its partner belongs to
\(J\cap Q\). These sets are used only in the proof. Neither lifting
method queries discarded columns.

The matching forces every cover to take at least \(|H|\) vertices in
this region, and taking \(H\) covers every incident edge. The same
argument works in \(G'\) with \(J\cap Q\) in place of \(J\). Removing
these regions leaves identical graphs because
\(U\setminus Q\subseteq J\). Thus both optima equal
\(|H|+\tau(G-(J\cup H))\).

\textbf{Relation to the half-integral kernel.} In any optimal fractional
cover of \(G\) the weight on \(J\cup H\) is exactly \(|H|\). The
matching gives the lower bound and assigning one to \(H\) and zero to
\(J\) attains that bound while preserving feasibility elsewhere. The
matched edges already consume the entire weight, so every discarded
vertex in \(U\setminus Q\) has weight zero. In particular all vertices
of positive weight in the half-integral reduction of \QRKcite{30} lie in
\(C\cup Q\). This inclusion does not determine which half-integral
optimum the other algorithm chooses. The connection between crowns and
linear programming reductions is classical \QRKcite{35}.

\subsubsection{7.5 Choosing or repairing a minimum
cover}\label{choosing-or-repairing-a-minimum-cover}

A minimum cover of \(G'\) can miss a discarded edge. Consider a star
with center \(c\), leaves \(q,u\), core \(C=\{c\}\) and \(Q=\{q\}\).
Both \(\{q\}\) and \(\{c\}\) cover the retained edge. Only \(\{c\}\)
covers \(cu\). We can favor the center when choosing the optimum, or
replace \(q\) after the solver returns it.

\phantomsection\label{lem:vc-tie}{} \textbf{Lemma 7.5} (Lifting by
tie-breaking). Let \(C\) be a vertex cover of \(G\), let
\(U=V(G)\setminus C\), and let \(Q\subseteq U\) satisfy
\(\nu(G[C,Q])=\nu(G[C,U])\). Among all minimum covers of
\(G'=G[C\cup Q]\), choose any \(S\) minimizing \(|S\cap Q|\). Then \(S\)
is a minimum cover of \(G\).

\emph{Proof.} Use the sets \(J,H\) from Section 7.4. Replace all choices
in \(H\cup(J\cap Q)\) by \(H\). This leaves a cover of \(G'\) because
all neighbors of \(J\) lie in \(H\). The matching into \(J\cap Q\) shows
that the replacement cannot increase the size. Since \(S\) has minimum
size, the size stays the same. If \(S\) contained any vertex of
\(J\cap Q\), the exchange would strictly decrease \(|S\cap Q|\),
contrary to our choice. Thus \(S\) contains none, and the matching
forces \(H\subseteq S\). Every discarded edge meets \(H\), so \(S\)
covers \(G\). No smaller cover of \(G\) exists because its restriction
would improve \(S\) in \(G'\). \(\square\)

The solver needs only \(G'\) and the labels in \(Q\). It can compare
covers first by size and then by their number of outside vertices.
Equivalently it can minimize \[
(|Q|+1)|S|+|S\cap Q|.
\] Saving one vertex outweighs every possible change in the second term.
This is the rule we use in Section 7.6.

\textbf{When the solver has already returned an optimum.} An ordinary
solver may have no way to enforce this second objective. In that case
the next lemma repairs its answer by bipartite matching and
reachability, without solving Vertex Cover again.

\phantomsection\label{lem:vc-lifting}{} \textbf{Lemma 7.6} (Repairing an
arbitrary optimum). Under the hypotheses of \hyperref[lem:vc-tie]{Lemma
7.5}, let \(S'\) be any minimum cover of \(G'\). Given \(G'\), its
partition and \(S'\), one can compute a minimum cover \(S^\star\) of
\(G\) in polynomial time with no additional input queries. The repair
keeps every vertex of \(S'\cap C\) and uses only outside vertices from
\(S'\cap Q\). \emph{Proof.} By Section 7.4,
\(r_{B'_\times}(W)=r_{B_\times}(W)\) for every \(W\subseteq C\). We use
this equality on the core vertices omitted by the solver.

Set \(W^\star:=C\setminus S'\). No enumeration over subsets of \(C\) is
needed. Since \(S'\) covers \(G'\), the set \(W^\star\) is independent
in \(G[C]\). Moreover, every neighbor in \(Q\) of a vertex of
\(W^\star\) must lie in \(S'\), and \(S'\cap C=C\setminus W^\star\).
Therefore

\[
\begin{aligned}
|S'|
&\ge |C|-|W^\star|+|N_{B'_\times}(W^\star)|\\
&\ge |C|-|W^\star|+r_{B'_\times}(W^\star)\\
&\ge \tau(G')\\
&=|S'|.
\end{aligned}
\]

The third inequality is \hyperref[lem:vc-rank-identity]{Lemma 7.3}
applied to \(G'\). Hence equality holds throughout. In particular,
\(\tau(G')=|C|-|W^\star|+r_{B'_\times}(W^\star)\), so \(W^\star\)
attains the maximum in \hyperref[lem:vc-rank-identity]{Lemma 7.3}.
Applying \hyperref[lem:vc-rank-identity]{Lemma 7.3} to both graphs and
using rank preservation gives the same value equality as in
\hyperref[thm:vc-preservation]{Theorem 7.4}. Thus

\[
\tau(G)=|C|-|W^\star|+r_{B_\times}(W^\star)=|C|-|W^\star|+r_{B'_\times}(W^\star).
\]

Compute a maximum matching \(M^\star\) in the completely known bipartite
graph \(B'_\times[W^\star,Q]\). Its size is
\(|M^\star|=r_{B'_\times}(W^\star)=r_{B_\times}(W^\star)\). Therefore
the same set of edges \(M^\star\), viewed inside the larger graph
\(B_\times[W^\star,U]\), is also maximum there.

Apply the standard alternating-path construction from Kőnig's theorem
\QRKcite[Ch. 1]{17} to \(M^\star\) in \(B'_\times[W^\star,Q]\). Start from
the unmatched vertices of \(W^\star\) and follow alternating paths. Let
\(Z_L\subseteq W^\star\) and \(Z_R\subseteq Q\) be the reachable left
and right vertices. Then \(K^\star:=(W^\star\setminus Z_L)\cup Z_R\) is
a minimum vertex cover of \(B'_\times[W^\star,Q]\), with
\(|K^\star|=|M^\star|\).

The alternating-path obstruction is visualized in
\hyperref[fig:vc-lifting]{Figure 2}.

\input{figures/02-lifting}

The only remaining question is whether a discarded vertex in
\(U\setminus Q\) could hide an uncovered edge. We show that this cannot
happen.

The set \(K^\star\) covers every edge whose right endpoint lies in \(Q\)
by the usual Kőnig argument. Suppose, for contradiction, that an edge
\(xu\) with \(u\in U\setminus Q\) were uncovered. Then \(x\in Z_L\), so
there is an alternating path from an unmatched left vertex to \(x\). The
discarded vertex \(u\) is unmatched by \(M^\star\), because every right
endpoint of \(M^\star\) lies in \(Q\). Appending the edge \(xu\) would
therefore create an augmenting path in the full graph
\(B_\times[W^\star,U]\).

But \(M^\star\) is already maximum in that full graph: its size is
\(r_{B'_\times}(W^\star)\), which equals the preserved rank
\(r_{B_\times}(W^\star)\). This contradiction shows that no hidden
uncovered edge exists. Hence \(K^\star\) covers all edges between
\(W^\star\) and \(U\).

Finally define \(S^\star:=(C\setminus W^\star)\cup K^\star\). Since
\(W^\star\) is independent, \(C\setminus W^\star\) covers every edge
inside \(C\); all remaining cross edges are covered by \(K^\star\); and
\(U\) is independent. Thus \(S^\star\) covers \(G\). Moreover,

\[
|S^\star|=|C|-|W^\star|+r_{B_\times}(W^\star)=\tau(G).
\]

The construction retains \(C\setminus W^\star=S'\cap C\). Every vertex
in \(Z_R\) has a neighbor in \(W^\star\) and hence belongs to
\(S'\cap Q\). The only computations after receiving \(S'\) are a
bipartite maximum matching and an alternating search on the known graph.
\(\square\)

\textbf{How the methods are related.} The repair minimizes the number of
outside vertices among minimum covers of \(G'\) that keep \(S'\cap C\).
To see this, remove those fixed core vertices from any such cover. The
remainder covers \(B'_\times[W^\star,Q]\) and has size \(|M^\star|\) by
the equalities above. It therefore takes exactly one endpoint per
matched edge and no unmatched vertex. In particular the unmatched left
roots are absent. Along an alternating path, each next right vertex must
be included to cover the incoming edge, and its matched left partner
must be excluded. Thus every such cover contains \(Z_R\). The repair
uses exactly \(Z_R\) on the right. With these right vertices fixed, the
matched edges force all remaining choices. Thus the restricted minimizer
is unique and the result is independent of the chosen maximum matching.
If the input already minimizes the outside count globally, the repair
leaves it unchanged, since it can only remove outside vertices and add
core vertices at fixed size.

The reverse implication can fail. Take a four-cycle with edges
\(yx_1,yx_2,qx_1,qx_2\), core \(\{x_1,x_2,y\}\) and \(Q=\{q\}\). There
are no discarded vertices. Starting from \(\{y,q\}\), repair must keep
\(y\) and hence keeps \(q\) as well. Global tie-breaking chooses
\(\{x_1,x_2\}\). Both are minimum covers.

\subsubsection{7.6 Residual solution and query
complexity}\label{residual-solution-and-query-complexity}

On the continuing branch, \(|C\cup Q|\le3k\). The selected columns
already specify every \(C\)--\(Q\) edge and \(Q\) is independent. Read
only the still unknown pairs inside \(C\). Choose a minimum cover of
\(G[C\cup Q]\) with the fewest vertices in \(Q\), breaking remaining
ties by a fixed label order. By \hyperref[lem:vc-tie]{Lemma 7.5} it is
already a minimum cover of \(G\). Return it if its size is at most
\(k\), and \textbf{NO} otherwise. Even enumerating all subsets takes
only \(2^{O(k)}\) classical time and no further input queries.

The extreme values of \(k\) are simple. If \(k\ge n-1\), any fixed set
of \(\max\{0,n-1\}\) vertices is a valid cover, so the answer is
\textbf{YES} with no graph queries. If \(k=0\), search for any edge in
\(O(n)\) queries using bounded-error quantum search \QRKcite{10}, \QRKcite{15}.
If \(k=n-2\), similarly search for a missing edge in \(O(n)\) queries
\QRKcite{15}: a missing pair \(uv\) yields the cover
\(V(G)\setminus\{u,v\}\), while a complete graph is a \textbf{NO}
instance. The last observation is discussed in the full version of Terao
and Mori \QRKcite{19}.

\phantomsection\label{thm:k-vc}{} \textbf{Theorem 7.7} (QRK
\(k\)-Vertex-Cover). For \(0\le k\le n\), there is a bounded-error
quantum search algorithm with the following query bounds:

\begin{itemize}
\tightlist
\item
  \(0\) queries when \(k\ge n-1\);
\item
  otherwise, \(O(n)\) queries when \(k=0\) or \(k=n-2\); and
\item
  in the remaining range \(1\le k\le n-3\), \[
  \boxed{O(n\sqrt k+k^2)}.
  \] With probability at least \(2/3\) the algorithm returns an explicit
  cover of size at most \(k\) if one exists and \textbf{NO} otherwise.
\end{itemize}

\emph{Proof.} The special cases were described above. Assume
\(1\le k\le n-3\).

Unfold Sections 7.1, 7.2 and 7.6 into one deterministic decision tree on
the \(N_{\rm edge}=\binom n2\) independent adjacency bits. Querying an
unordered pair costs one graph query. All scan orders and matching, path
and cover choices are fixed by the transcript. Use a common cache. The
early exits are sound because either matching with more than \(k\) edges
rules out a cover of size \(k\). On the remaining branches, Theorem 5.13
and Lemma 7.5 prove the correctness of the decoded answer.

In the initial scan, assign cost \(\sqrt{(k+1)/N_{\rm edge}}\) to a
negative answer and \(\sqrt{N_{\rm edge}/(k+1)}\) to a positive answer.
There are at most \(N_{\rm edge}\) negative answers and at most \(k+1\)
positive answers, counting the edge that triggers rejection. Thus the
scan costs at most \(2\sqrt{N_{\rm edge}(k+1)}\) on every path. The
cross stage uses the reciprocal costs in Lemma 5.5. Its side sizes are
known at the start of that stage on each path. Charge one for either
outcome of each remaining core query. Every node now has reciprocal
costs, and every path has total cost at most \[
2\sqrt{N_{\rm edge}(k+1)}+4k\sqrt n+4k^2+\binom{2k}{2}
=O(n\sqrt k+k^2),
\] where \(k\sqrt n\le n\sqrt k\) for \(k\le n\). Each selected column
is completed once, reusing every previously queried bit. Apply Lemma 5.4
to the whole tree. With probability at least \(2/3\) we recover the
correct leaf, which determines the complete answer. No separate
amplification over rows, columns or output bits is needed. \(\square\)

\phantomsection\label{cor:k-vc-range}{} \textbf{Corollary 7.8} (Optimal
range for Vertex Cover). Uniformly for \(1\le k\le n^{2/3}\) and
sufficiently large \(n\), \[
\mathcal Q_{\mathrm{search}}(k\text{-Vertex-Cover})
=\Theta(n\sqrt k),\qquad
\mathcal Q_{\mathrm{decision}}(k\text{-Vertex-Cover})
=\Theta(n\sqrt k).
\]

\emph{Proof.} Here \(k^2\le n\sqrt k\). For \(n\ge8\) the range lies in
\(k\le n/2\), so the decision lower bound of Terao and Mori \QRKcite{1},
\QRKcite[Theorem 1.2]{19} applies with \(\varepsilon=1/2\). Search solves
decision by discarding the witness. Theorem 7.7 provides the matching
upper bound. The same argument applies to \(1\le k\le c n^{2/3}\) for
any fixed \(c>0\), with constants depending on \(c\). \(\square\)

\phantomsection\label{rem:vc-strict-comparison}{} \textbf{Remark 7.9}
(Comparison with earlier bounds). The common scale of \QRKcite{30} and
Theorem 7.7, namely \(n\sqrt k+k^2\), improves on the displayed bound
\(n\sqrt k+k^{3/2}\sqrt n\) of \QRKcite{1} by a factor tending to infinity
when \(\sqrt n=o(k)\) and \(k=o(n)\). Indeed, dividing the two terms by
\(k^{3/2}\sqrt n\) gives \(\sqrt n/k\) and \(\sqrt{k/n}\). For
\(k=O(\sqrt n)\) \QRKcite{1} already achieves the optimal scale. The
cutting-plane approach to the cross matching, followed by an explicit
residual read, gives \(O(n\sqrt{k\log(2+n)}+k^2)\). At
\(k\asymp n^{2/3}\) the weighted approach removes a factor of order
\(\sqrt{\log n}\) from that expression.

\textbf{Budgets near the graph order.} For fixed \(c=n-k\ge3\), a cover
of size at most \(k\) exists exactly when the complement contains a
\(c\)-clique. For \(c=3\), Le Gall's triangle-finding algorithm \QRKcite{45}
uses \(\widetilde O(n^{5/4})\) queries, suppressing polylogarithmic
factors. Verify the three complement edges of the reported triangle and
return all vertices outside it as the cover. If no triangle is returned
or verification fails, report \textbf{NO}.

For general fixed \(c\ge3\), the fixed-subgraph detector \QRKcite{43} takes
\(O_c(n^{2-\delta_c})\) queries for some \(\delta_c>0\). To recover a
witness, randomly color vertices with \(c\) colors and suppress
same-color edges. A fixed clique survives with probability \(c!/c^c\),
so a constant number of independent colorings suffices for fixed \(c\).
Test the colored graphs until the first positive answer, reporting
\textbf{NO} if none succeeds. Then repeatedly split a nonsingleton color
class into two nearly equal parts, test one part with the other classes
and keep it if the test succeeds. Otherwise keep the other part. Every
surviving clique uses each color once. After \(O_c(\log n)\) tests the
surviving vertices specify the independent set to omit. Amplify each
test to error at most \(1/(6T)\) for a worst-case test count \(T\), and
choose enough colorings to make the miss probability at most \(1/6\).
Each test query costs at most one adjacency query by Section 3.1 and a
local complement flip. The total is \(o(n^2)\) even with the logarithmic
overhead. This separate regime does not follow from the uniform QRK
upper bound.

\hyperref[app:alternatives]{Appendix D} derives the bound of Theorem 7.7
from general matching \QRKcite[Theorem 1.9]{19}.

\par

%% file: figures/02-lifting.tex
\begin{figure}[H]
\phantomsection\label{fig:vc-lifting}
\centering
\begin{tikzpicture}[
  >=Stealth,
  v/.style={circle,draw,minimum size=6mm,inner sep=0pt,font=\small},
  chosen/.style={circle,draw,fill=black!8,minimum size=6mm,inner sep=0pt,font=\small},
  region/.style={draw,rounded corners,inner sep=4mm},
  matching/.style={line width=1.2pt},
  alt/.style={line width=0.55pt},
  hypothetical/.style={dashed,line width=0.8pt},
  edgelabel/.style={font=\scriptsize,fill=white,inner sep=1.2pt}
]
  \node[v] (x0) at (-2.3,0.95) {$x_0$};
  \node[v] (x1) at (-2.3,0.0) {$x$};
  \node[chosen] (x2) at (-2.3,-0.95) {$x_2$};
  \node[region,fit=(x0)(x1)(x2)] (W) {};
  \node[font=\small,anchor=south] at ([yshift=2.2mm]W.north) {$W^\star$};

  \node[chosen] (y1) at (0,0.55) {$y_1$};
  \node[v] (y2) at (0,-0.65) {$y_2$};
  \node[region,fit=(y1)(y2)] (Q2) {};
  \node[font=\small] at (0,1.72) {$Q$};

  \node[v] (u) at (2.65,0.0) {$u$};
  \node[draw,dashed,rounded corners,inner sep=3mm,fit=(u)] (Ud) {};
  \node[font=\small] at (2.65,0.96) {$U\setminus Q$};

  \draw[alt] (x0) -- (y1);
  \draw[matching] (x1) -- (y1);
  \draw[matching] (x2) -- (y2);
  \draw[hypothetical,->] (x1) -- node[pos=0.62,above=3pt,edgelabel] {$xu?$} (u);

  \node[font=\scriptsize,align=left] at (-4.5,0.45) {$Z_L=\{x_0,x\}$\\$W^\star\setminus Z_L=\{x_2\}$};
  \node[font=\scriptsize,align=center] at (0,-1.58) {$Z_R=\{y_1\}$};
  \node[font=\scriptsize,align=center] at (0,-2.08) {shaded vertices form $K^\star$; thin edge: alternating reachability; thick edges: $M^\star$};
\end{tikzpicture}
\caption{Vertex-Cover witness lifting. Reachability from unmatched left vertices defines $Z_L$ and $Z_R$, and K\H{o}nig's cover is $K^\star=(W^\star\setminus Z_L)\cup Z_R$ (shaded vertices). A hypothetical uncovered edge from $Z_L$ to $U\setminus Q$ would create an augmenting path.}
\end{figure}

%% file: sections/08-paths-cycles-packing.tex
\subsection{8. Truncated QRK for Paths, Cycles, and
Packing}\label{sec:paths-cycles}

For each application we cap the lists (Theorem 4.7), compress them
(Corollary 4.10) and store the core graph and all surviving incidences
\(E^\star\). Each incidence certifies the edges required for one role.
An isolated role needs only a label. Every solution in the resulting
graph uses actual edges, so it lifts unchanged. The remaining task is to
show how an input solution can be rerouted into this graph as in
Corollary 4.8.

\textbf{Size for \(\ell\ge1\).} The core adds \(O(\ell)\) vertices and
\(O(\ell^2)\) possible edges to the counts below.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Demand system
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Raw outside labels
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Final outside labels
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Final certified incidences
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Pair demands for paths and cycles & \(O(\ell^3)\) & \(O(\ell^2)\) &
\(O(\ell^3)\) \\
Role demands for fixed \(H\) with \(\Delta=\Delta(H)\ge1\) &
\(O_H(\ell^{\Delta+1})\) & \(O_H(\ell^\Delta)\) &
\(O_H(\ell^{\Delta+1})\) \\
\end{longtable}

\textbf{Shared cost for pair demands.} Use \(b=n\) positions, treating
core labels as isolated in the demand graph (Remark 4.5). A vertex
outside the cover can connect two core vertices. Testing this role uses
two adjacency bits and constant query cost including uncomputation. The
four constructions use \(a=O(\ell^2)\) demands and a cap \(m=O(\ell)\).
Theorem 4.7 costs \(O(a\sqrt{mb})=O(\ell^{5/2}\sqrt n)\). At most \(am\)
incidences and \(a\) outside labels survive. Read the core in
\(O(\ell^2)\) queries and solve classically. We may always choose the
cheaper of this procedure and the complete read in
\hyperref[sec:vc-baseline]{Section 3.4}.

\textbf{Problem conventions.} Long Cycle\([\mathrm{vc}]\) and Long
Path\([\mathrm{vc}]\) ask for a simple cycle or path on at least
\(\lambda\) vertices. Disjoint Cycles\([\mathrm{vc}]\) asks for at least
\(p\) pairwise vertex-disjoint cycles. Disjoint Paths\([\mathrm{vc}]\)
has pairwise distinct terminals \((s_i,t_i)_{i=1}^p\) and asks for
pairwise vertex-disjoint paths joining all prescribed pairs. For either
disjointness problem, \(p=0\) gives the empty solution. For \(\ell=0\)
the graph is edgeless, excluding a positive number of cycles or paths
between distinct terminals.

\subsubsection{8.1 Pair demands: Long Cycle}\label{subsec:long-cycle}

If \(\ell=0\), the graph is edgeless. Assume \(\ell\ge1\). Every simple
cycle uses at most \(\ell\) vertices of \(I\) and hence at most
\(2\ell\) vertices in total, so \(\lambda>2\ell\) is an immediate
\textbf{NO} instance.

Following the pair construction of \QRKcite[Rule 1]{7}, for
\(\{x,y\}\subseteq X\), an outside vertex \(u\in I\) realizes the
connector demand \(\{x,y\}\) when \(xu,yu\in E(G)\). A \(4\)-cycle can
use two different outside vertices with the same pair of core neighbors,
so we use the duplicated labels of \QRKcite[proof of Corollary 1]{7}: \[
D=\binom X2\times\{1,2\}.
\]

\phantomsection\label{lem:pair-twice-cycle}{} \textbf{Lemma 8.1.} On a
simple cycle, a fixed unordered pair \(\{x,y\}\subseteq X\) can occur as
the two cycle-neighbors of vertices in \(I\) at most twice. If it occurs
twice, the cycle is \(x-u-y-v-x\).

\emph{Proof.} If two outside vertices \(u,v\) both have cycle-neighbor
set \(\{x,y\}\), the four edges \(xu,uy,yv,vx\) already use both cycle
incidences at \(x\) and at \(y\). Hence the entire cycle is
\(x-u-y-v-x\), and a third such outside vertex is impossible.
\(\square\)

\phantomsection\label{cor:cycle-generic-instantiation}{}
\textbf{Corollary 8.2} (Certified Long-Cycle representatives). There is
a bounded-error construction using \(O(\ell^{5/2}\sqrt n)\) queries
that, together with the known graph \(G[X]\), permits each simple cycle
to be rerouted to a cycle of the same length in the certified graph. At
most \(\ell(\ell-1)\) outside vertices remain after compression.

\emph{Proof.} Set \(m=\ell\). The shared construction with
\(a=\ell(\ell-1)\) gives the cost and label count.

Keep the cyclic order of the core vertices and mark the slots occupied
by outside vertices. By Lemma 8.1 these slots admit distinct demand
labels, and there are at most \(\ell\) slots. Corollary 4.10 fills them
injectively, certifying both edges at each slot. Direct core edges
remain in \(G[X]\). This preserves simplicity and length, including the
two slots of a four-cycle and the zero slots of a core-only cycle. Thus
Definition 4.2 holds. \(\square\)

\phantomsection\label{thm:long-cycle}{} \textbf{Theorem 8.3} (QRK Long
Cycle\([\mathrm{vc}]\)). Long Cycle\([\mathrm{vc}]\) has a bounded-error
search algorithm using \[
O\!\left(\min\{\ell^{5/2}\sqrt n+\ell^2,\,n\ell\}\right)
\] queries. For positive \(\ell\) the truncated branch is \(o(n\ell)\)
when \(\ell=o(n^{1/3})\).

\emph{Proof.} Corollary 8.2 preserves each target cycle. Apply the
shared cost calculation above. \(\square\)

\subsubsection{8.2 Variants of pair
demands}\label{variants-of-pair-demands}

\paragraph{Long Path}\label{long-path}

For \(\lambda\le1\) return any vertex if one exists and \textbf{NO}
otherwise. For \(\lambda\ge2\) an empty cover implies \textbf{NO}.
Assume henceforth that \(\ell\ge1\) and \(\lambda\ge2\). A simple path
has at most \(\ell+1\) outside vertices and at most \(2\ell+1\) vertices
in total, so \(\lambda>2\ell+1\) is an immediate \textbf{NO} instance.

\phantomsection\label{cor:long-path}{} \textbf{Corollary 8.4} (Long
Path). The bounded-error search bound of Theorem 8.3 also holds for Long
Path with a supplied cover.

\emph{Proof.} Add a universal vertex \(z\) to both the graph and its
cover \QRKcite[Corollary 1]{7}. A path on \(\lambda\ge2\) vertices closes
through \(z\) to give a cycle on \(\lambda+1\) vertices. Conversely,
from a cycle of length at least \(\lambda+1\), delete \(z\) if present
or one cycle edge otherwise. Either operation gives a qualifying path in
\(G\). Queries involving \(z\) have known answers, and replacing
\((n,\ell)\) by \((n+1,\ell+1)\) changes the bound only by a constant
factor for \(\ell\ge1\). \(\square\)

\paragraph{Disjoint Cycles}\label{disjoint-cycles}

\phantomsection\label{prop:disjoint-cycles}{} \textbf{Proposition 8.5}
(Disjoint Cycles). The bounded-error search bound of Theorem 8.3 holds
for Disjoint Cycles with a supplied cover.

\emph{Proof.} Use two labels per pair and \(m=\ell\) as in Corollary
8.2. Different cycles cannot use the same pair because they would share
its endpoints. Across all cycles the number of outside vertices is at
most the number of used core vertices. A single injection for all slots
therefore preserves disjointness as well as each cyclic order. The
shared cost applies. \(\square\)

\paragraph{Disjoint Paths with prescribed
terminals}\label{subsec:disjoint-paths}

Following the terminal reduction in \QRKcite[Corollary 1]{7}, let
\((s_1,t_1),\ldots,(s_p,t_p)\) be pairwise distinct terminals, and
assume every requested path is nontrivial. Because \(I\) is independent,
every solution path contains a vertex of \(X\); vertex-disjointness
therefore implies \(p\le\ell\). Hence \(p>\ell\) is an immediate
\textbf{NO} instance.

On the continuing branch, let \[
\mathcal T:=\{s_1,t_1,\ldots,s_p,t_p\},\qquad C:=X\cup\mathcal T,\qquad U:=V(G)\setminus C.
\] Then \(|C|\le3\ell\), \(U\) is independent and terminal-free, and
every outside solution vertex is an internal path vertex with two
neighbors in \(C\). Use one copy of every pair demand \(D=\binom C2\).

A fixed pair \(\{x,y\}\subseteq C\) cannot be used by two outside
vertices in a vertex-disjoint-path solution. If they lie on different
paths, those paths share \(x\) and \(y\); if they lie on the same simple
path, the four incident path edges create a cycle. Since all \(2p\)
endpoints are in \(C\), the total number of outside vertices is at most
\(|C|-p\le3\ell\).

\phantomsection\label{thm:disjoint-paths}{} \textbf{Theorem 8.6}
(Disjoint Paths). The bounded-error search bound of Theorem 8.3 holds
for Disjoint Paths with a supplied cover and pairwise distinct
prescribed terminals.

\emph{Proof.} Cap at \(m=\min\{3\ell,n\}\). The preceding bounds give at
most \(m\) slots with distinct demands. Fix the ordered core vertices on
each path, including both terminals. Each successive pair uses a core
edge or a slot with both incident edges certified. A single injection
across all paths preserves simplicity, disjointness and the prescribed
pairing. Since \(|C|\le3\ell\), the shared cost applies. \(\square\)

\phantomsection\label{cor:pair-fixed}{} \textbf{Corollary 8.7} (Fixed
supplied cover for paths and cycles). For each fixed \(\ell\ge4\), Long
Cycle, Long Path, Disjoint Cycles and Disjoint Paths each have
worst-case decision and search complexity \(\Theta_\ell(\sqrt n)\) over
targets.

\emph{Proof.} Theorem 8.3, Corollary 8.4, Proposition 8.5 and Theorem
8.6 give the upper bounds. Proposition 3.1 supplies the lower bounds
already at constant targets or one prescribed pair. \(\square\)

For growing \(\ell\), the ratio of the truncated upper bound to the
lower-bound scale \(\sqrt{n\ell}\) is \(\ell^2+\ell^{3/2}/\sqrt n\).
Taking the cheaper complete read reduces the comparison to
\(O(\min\{\ell^2,\sqrt{n\ell}\})\). Whether one can close the gap by
avoiding separate scans for all pairs remains open.

\subsubsection{\texorpdfstring{8.3 Role demands: fixed
\(H\)-Packing}{8.3 Role demands: fixed H-Packing}}\label{sec:h-packing}

Let \(H\) be a fixed simple graph, write \(h:=|V(H)|\) and
\(\Delta:=\Delta(H)\), and consider packing pairwise vertex-disjoint
non-induced copies of \(H\) in a graph \(G\) with supplied vertex cover
\(X\), \(|X|=\ell\). If \(p=0\), the answer is trivially \textbf{YES}.
If \(H\) is edgeless, the answer is determined by \(n\ge ph\) without
adjacency queries. If \(n<ph\), the requested copies cannot fit and we
answer \textbf{NO}. Assume henceforth that \(H\) has an edge and
\(p\ge1\), and set \(U:=V(G)\setminus X\).

We specialize the neighborhood marking in \QRKcite[Algorithm 1]{8} to the
required edges of a pattern role. Because \(U\) is independent, if a
non-isolated pattern role \(\rho\in V(H)\) is mapped into \(U\), every
pattern neighbor of \(\rho\) is mapped into \(X\). A \emph{role demand}
is therefore a pair \((\rho,N_\rho)\), where \(N_\rho\subseteq X\) is
the set of required images of the neighbors of \(\rho\). For each
non-isolated role \(\rho\) and each \(N_\rho\subseteq X\) with
\(|N_\rho|=\deg_H(\rho)\), introduce the demand \((\rho,N_\rho)\),
realized by \(u\in U\) when \[
N_\rho\subseteq N_G(u).
\] There are \(O_H(\ell^\Delta)\) non-isolated role demands, and a clean
role-demand query costs \(O_H(1)\) graph queries.

By Lemma A.2, every copy uses at least \(\tau(H)\) vertices of \(X\), so
a packing has at most \[
K:=\left\lfloor\frac{\ell}{\tau(H)}\right\rfloor
\] copies. If \(p>K\), reject. Across any feasible packing the total
number of outside role-images is at most \[
m_H:=hK=O_H(\ell).
\] For each isolated pattern role, include \(K\) labelled copies of the
empty-neighborhood demand. Lemma A.1 ensures that a fixed non-isolated
role demand is used at most once across a vertex-disjoint packing.

\phantomsection\label{thm:h-packing}{} \textbf{Theorem 8.8} (Truncated
role-demand QRK for fixed \(H\)-Packing\([\mathrm{vc}]\)). For every
fixed graph \(H\) containing an edge, there is a bounded-error search
algorithm using \[
O_H\!\left(
\min\{\ell^{\Delta+1/2}\sqrt n+\ell^2,\,n\ell\}
\right)
\] queries. The truncated branch retains \(O_H(\ell^\Delta)\) outside
vertices and at most \(O_H(\ell^{\Delta+1})\) certified incidences. For
positive \(\ell\) its query cost is \(o(n\ell)\) whenever \[
\ell=o\!\left(n^{1/(2\Delta-1)}\right).
\]

\emph{Proof.} Use \(m=\min\{hK,n\}\). Lemmas A.1 and A.2 ensure distinct
demands for the outside roles within this cap. A single assignment
preserves disjointness across copies.
\hyperref[app:h-packing-details]{Appendix A} gives the edge-by-edge
verification and cost calculation.

\phantomsection\label{prop:h-degree-one-matching}{} \textbf{Proposition
8.9} (Maximum-degree-one patterns reduce to Matching). Suppose \(H\) has
at least one edge and \(\Delta(H)=1\). Then for fixed integers \(r\ge1\)
and \(h_0\ge0\), \[
H=rK_2\mathbin{\dot\cup}h_0K_1.
\] For every graph \(G\) and nonnegative integer \(p\), \(G\) contains
\(p\) vertex-disjoint non-induced copies of \(H\) if and only if \[
\nu(G)\ge rp
\qquad\text{and}\qquad
|V(G)|\ge p(2r+h_0).
\]

\emph{Proof.} A packing contains \(rp\) pairwise disjoint required edges
and uses \(p(2r+h_0)\) vertices. Conversely, choose \(rp\) edges from a
matching, partition them into \(p\) groups of \(r\), and use any
remaining \(h_0p\) vertices for the isolated roles. Extra edges do not
matter for non-induced copies. \(\square\)

Thus, for \(\Delta(H)=1\), first check the vertex count without graph
queries. If \(n<p(2r+h_0)\), answer \textbf{NO}; in particular,
\(rp>\lfloor n/2\rfloor\) is also an immediate \textbf{NO} condition for
the required matching. Otherwise invoke
\hyperref[thm:k-matching]{Theorem 6.2} with \(k=rp\) and combine the
returned matching with the free vertex-count check above. Depending on
the regime, either this Matching reduction or Theorem 8.8 may be
preferable.

\subsubsection{\texorpdfstring{8.4 Lower bound and fixed-cover
complexity for
\(H\)-Packing}{8.4 Lower bound and fixed-cover complexity for H-Packing}}\label{sec:h-packing-lower}

A single missing pattern vertex lets us encode unstructured search. Two
choices determine the range of the reduction. We count only non-isolated
pattern vertices, since isolated roles can use any unused labels. We
also choose the missing vertex outside a minimum vertex cover of the
pattern. Its entire neighborhood then lies in that cover, so the same
supplied cover works for every search input.

\phantomsection\label{prop:h-packing-or}{} \textbf{Proposition 8.10} (OR
lower bound for fixed-pattern packing). Let \(H\) be a fixed simple
graph with at least one edge. Write \(h=|V(H)|\) and let \(h_+\) be its
number of non-isolated vertices. For integers \(p\ge1\), \(n\ge ph\) and
\(p\tau(H)\le\ell\le n\), deciding whether an \(n\)-vertex graph with a
supplied vertex cover of size exactly \(\ell\) contains \(p\)
vertex-disjoint non-induced copies of \(H\) requires \[
\Omega\!\left(\sqrt{n-p h_+ +1}\right)
\] bounded-error adjacency queries in the worst case. The same lower
bound holds for search.

\emph{Proof.} Let \(H_+\) be obtained by deleting the isolated vertices
of \(H\). This leaves \(\tau(H_+)=\tau(H)\). Choose a minimum vertex
cover \(A\) of \(H_+\). Since deleting any one vertex from the full
vertex set of a simple graph leaves a vertex cover, \(|A|\le h_+-1\).
Choose \(v\in V(H_+)\setminus A\). Then \(v\) has positive degree and
\(N_{H_+}(v)\subseteq A\).

On \(p h_+-1\) fixed labels put \(p-1\) disjoint copies of \(H_+\) and
one copy of \(H_+-v\). The last copy will be called the incomplete copy.
The remaining \[
N_H=n-p h_++1\ge1
\] labels are \(u_1,\ldots,u_{N_H}\). Given \(x\in\{0,1\}^{N_H}\), join
\(u_i\) to the images of all neighbors of \(v\) in the incomplete copy
if \(x_i=1\). Leave \(u_i\) isolated if \(x_i=0\). Add no other edges.

The images of \(A\) in all \(p\) pieces form a cover \(X_0\) of size
\(p\tau(H)\). All its vertices survive the deletion of \(v\), and every
optional edge meets \(X_0\). Extend \(X_0\) by any fixed
\(\ell-p\tau(H)\) other labels to obtain the supplied cover \(X\). This
choice is independent of \(x\). Even labels \(u_i\) placed in \(X\)
retain their optional edges, since a supplied cover may contain both
endpoints of an edge. Thus padding does not reduce \(N_H\).

If \(x=0^{N_H}\), at most \(p h_+-1\) host vertices have positive
degree. Any packing would need \(p h_+\) distinct positive-degree
vertices, so the answer is \textbf{NO}. If \(x_i=1\), use \(u_i\) as the
missing vertex. We now have \(p\) disjoint copies of \(H_+\). At least
\(n-p h_+\ge p(h-h_+)\) unused vertices remain. Assign distinct unused
vertices to the isolated roles. Extra host edges do not affect a
non-induced copy. This gives a packing even if several bits are one.

Section 3.1 applies even though several edges can depend on the same bit
\(x_i\). One ordinary XOR query suffices for each adjacency query.

The packing decision therefore computes \(\mathsf{OR}_{N_H}\). Its
quantum lower bound \QRKcite{11} proves the claim. A search algorithm
distinguishing a packing from \textbf{NO} also decides the problem.
\(\square\)

\phantomsection\label{cor:h-packing-fixed}{} \textbf{Corollary 8.11}
(Exact order for fixed supplied cover size). Fix \(H\) containing an
edge and fix \(\ell\). For every integer \(p\) with
\(1\le p\le\lfloor\ell/\tau(H)\rfloor\), both decision and search for
\(p\) copies have bounded-error query complexity \[
\Theta_{H,\ell}(\sqrt n)
\] as \(n\) grows. In particular, the worst case over targets has this
order for every fixed \(\ell\ge\tau(H)\).

\emph{Proof.} The allowed positive targets are bounded independently of
\(n\). For sufficiently large \(n\) we have \(n\ge ph\) and
\(n-p h_++1=\Theta(n)\) uniformly over those targets. Apply
\hyperref[prop:h-packing-or]{Proposition 8.10} for the lower bound and
\hyperref[thm:h-packing]{Theorem 8.8} for the search upper bound. The
worst-case lower bound already follows by choosing \(p=1\). \(\square\)

\textbf{Boundary cases.} If \(p\tau(H)>\ell\), Lemma A.2 rules out the
packing without queries. If \(n<ph\), there are too few vertices. The
empty target and edgeless patterns are handled by the size tests in
Section 8.3. In particular, for \(\ell<\tau(H)\) every positive target
for a pattern containing an edge is impossible. The lower bound
establishes the dependence on \(n\) for fixed \(\ell\) and leaves the
optimal joint dependence on \(n\) and growing \(\ell\) open.

\par

%% file: sections/09-discussion.tex
\subsection{9. Discussion and Limitations}\label{sec:discussion}

\subsubsection{9.1 Labels, incidences and
storage}\label{labels-incidences-and-storage}

Corollary 4.10 retains at most \(a\) candidate labels but may need
\(am\) explicit incidences.

The incidence bound can be larger even for an optimal choice of labels.
Suppose \(a\ge 2m\) and \(m\ge1\), with exactly \(m\) candidates, each
adjacent to all \(a\) demands. Every \(m\)-subset of demands must still
be matchable. If any candidate were absent from the lists of \(m\)
demands, those demands would have at most \(m-1\) available candidates
between them. Each candidate must therefore occur in at least \(a-m+1\)
lists. This forces at least \(m(a-m+1)=\Omega(am)\) incidences in any
explicit subrelation preserving all these sets. This lower bound counts
explicit incidences. It leaves open how compactly one can encode them.

Compression reduces the final label count. Computing the matching after
extraction can still require holding the raw lists, and the query bound
does not provide a peak-memory bound. A more selective guarantee for a
particular application might allow fewer incidences.

\subsubsection{9.2 Query complexity versus total running
time}\label{query-complexity-versus-total-running-time}

Time-efficient matching algorithms \QRKcite{40}, \QRKcite{41} illustrate a
separate goal. Blikstad et al.~\QRKcite{3} describe a polynomial-time
alternative to exact centroids, and Beigi et al.~\QRKcite{20} give efficient
simulations under additional implementation assumptions. Applying those
results here would require checking the iteration count, the cost of
navigating the tree and the cost of decoding a leaf. Query bounds alone
also allow exponential classical residual searches.

\subsubsection{9.3 Query cost of reading an arbitrary residual
graph}\label{sec:vc-kernel-barrier}

The quadratic term in Theorem 7.7 pays for completing selected columns
and reading unknown core edges. Recovering an arbitrary string of
\(N_{\rm core}=\Theta(k^2)\) core bits would reveal its parity and hence
requires \(\Omega(N_{\rm core})\) queries \QRKcite{26}, \QRKcite{38}. Van Dam
\QRKcite{25} recovers it in \(N_{\rm core}/2+O(\sqrt{N_{\rm core}})\)
queries.

\hyperref[thm:rect-columns]{Theorem 5.9} gives a related bound for
complete matched columns on an unrestricted cross graph. Both arguments
start from scratch. An earlier scan can reveal bits and constrain the
remaining graph, and a solver might recover a cover from less
information. Neither bound proves a quadratic cost for Vertex Cover.

\subsubsection{9.4 Limits of replacement}\label{limits-of-replacement}

A graph \emph{modulator} is a vertex set whose removal leaves a graph in
a simpler class. Even a small modulator does not ensure replacement.
Induced subgraphs require nonedges as well as edges, which the positive
tests of Section 8 omit. For Dominating Set, discarded vertices still
need to be dominated. Preserving the roles of selected candidates alone
leaves this obligation unchecked.

\subsubsection{9.5 Workflow satisfiability with user-independent
constraints}\label{sec:non-graph-scope}

Suppose a payment must be prepared, checked and approved. The preparer
and approver must differ, and one of them must also check the payment.
There are two possible groupings. A matching that assigns a different
user to each individual task violates the policy. We would like to
preserve both groupings whenever both are feasible.

In the workflow satisfiability problem [\ref{ref:36}, \ref{ref:37}], a plan assigns each
of \(h\) tasks to one of \(b\) users. We count coherent XOR queries to
the authorization bit \(A(i,u)\) for task \(i\) and user \(u\). A plan
must use only authorized assignments. The known policy is
\emph{user-independent} if it depends only on which tasks share a user.
Such a grouping is a partition of the tasks, called a \emph{pattern}. We
seek an authorized plan satisfying the policy, or \textbf{NO}.

Cohen et al.~\QRKcite[Theorem 2]{44} proved that workflow satisfiability
with user-independent constraints is fixed-parameter tractable in the
number of tasks. The classical pattern method \QRKcite{36} tests a pattern
by matching its blocks to distinct authorized users. For well-behaved
languages of regular, intersection-closed constraints, Gutin, Kratsch
and Wahlström \QRKcite[§4.1]{37} give a polynomial-time reduction to an
equivalent instance with at most \(h\) users.

Here we ask how many authorization bits we must query to preserve every
allowed pattern at once. A \emph{summary} consists of classical data
from which one can test each allowed pattern and recover a plan for it
when feasible, without further queries. With probability at least
\(2/3\), the same summary must work for all allowed patterns.

\phantomsection\label{thm:workflow}{} \textbf{Theorem 9.1} (Workflow
representatives). Let \(h,b\ge1\). Let \(D\) consist of the distinct
blocks occurring in the allowed patterns, \(a=|D|\) and
\(q=\min\{a,b\}\). One can produce a summary consisting of at most \(q\)
original user labels and their authorization columns in
\(O(h\sqrt{bq})\) bit queries. For fixed \(h\ge1\), worst-case search
and decision both cost \(\Theta_h(\sqrt b)\).

Theorem 9.1 applies to any known user-independent policy. Its user bound
can exceed \(h\) because blocks from different patterns can overlap. For
example, if every partition is allowed, every nonempty task subset
occurs as a block, so \(a=2^h-1\). The guarantee concerns the query cost
of producing one reusable summary on the original tasks and user labels.

\emph{Proof.} \textbf{Demands and replacement.} The core consists of the
tasks and policy. Enumerate the allowed partitions using only this
information. If none is allowed the empty summary suffices. Each block
\(B\in D\) demands one user \(u\) authorized for every task in \(B\), so
\(R(B,u)=\bigwedge_{i\in B}A(i,u)\). A plan's nonempty user classes are
exactly the blocks of its pattern. They are assigned injectively to
precisely the users it employs. Reassigning whole blocks to distinct
eligible users preserves both authorization and the pattern. Conversely
any plan on retained columns is valid on the original labels. This
verifies Definition 4.2 in the induced model. By Corollary 4.4 it
suffices to retain a transversal-complete user set.

\textbf{Selecting users.} Initially keep no users. In a fixed order,
retain a new user if the enlarged set of retained users can still be
matched to distinct blocks of \(D\). This test uses the retained columns
and the new column. The matching here chooses representatives. Its
blocks may overlap and need not form a plan.

At the end take a matching saturating the retained users. If a larger
matching existed, an augmenting path would also match a discarded user
while keeping all retained users matched. Restrict this enlarged
matching to that user and the users already retained when it was
examined. It would have passed the test, a contradiction. Thus the final
matching is maximum. \hyperref[thm:rank-preservation]{Theorem 5.13}
gives the required simultaneous guarantee.

\textbf{Paying for columns.} Write \(x_u=(A(1,u),\ldots,A(h,u))\). At
each node, partition the \(2^h\) possible column values according to the
selection test. All discarded values, including the all-zero column,
label one predicted edge. Each accepted value labels its own edge, so
the scan records the entire column and its user index. These labels form
a partition as required by the generalized decision tree of Beigi and
Taghavi \QRKcite[Theorem 4(i)]{18}. The depth is at most \(b\). Each wrong
prediction adds a user, and the retained users match injectively into
\(D\). Thus there are at most \(q\) wrong predictions on any path,
giving \(O(\sqrt{bq})\) symbol queries.

The oracle returns a column coherently, even though the tree groups some
values together. To implement
\(|u,z\rangle\mapsto|u,z\oplus x_u\rangle\), query \(A(i,u)\) into bit
\(i\) of the \(h\)-bit register \(z\) for each \(i\). This uses \(h\)
bit queries even in superposition over users. For addition modulo
\(2^h\) instead of bitwise XOR, load \(x_u\) into a clean register, add
it to \(z\) and reverse the load. Either convention costs \(O(h)\) bit
queries per symbol, giving \(O(h\sqrt{bq})\) in total.

For each allowed pattern the solver can now match its blocks to distinct
retained users and return the first successful assignment. If none
succeeds it returns \textbf{NO}.

Finally, \(a\le2^h-1\). For the lower bound require one user to perform
all tasks. Make every task except the first universally authorized.
Feasibility is OR on the first task's \(b\) bits \QRKcite{11}. The same
bound applies to search. A query on a constant row uses the routing rule
of Section 3.1. \(\square\)

The summary can be reused for any subfamily of the original patterns.
For example, requiring the checker to be the approver selects just one
of the two payment patterns. A condition naming a specific checker need
not survive replacement. The query bound improves on a full read of
\(hb\) bits when \(a=o(b)\). For example, if each user may perform at
most two tasks, \(a\le h+\binom h2\) and the bound is \(O(h^2\sqrt b)\),
below the full read when \(h=o(\sqrt b)\). For unrestricted patterns
\(a\) can grow exponentially in \(h\). Enumerating patterns may be
expensive in either case. \hyperref[app:workflow]{Appendix B} shows why
preserving every pattern can itself be costly.

\par

%% file: sections/10-conclusion.tex
\subsection{10. Conclusion and Future Work}\label{sec:conclusion}

The examples isolate three different needs. Matching needs labels
through which a residual solver can query edges. Vertex Cover needs
enough information to lift an optimum. Paths, cycles, packing and
workflows can use explicit certificates for the assignments they retain.

Can a Vertex Cover solver lift a witness without learning the whole
residual graph? Can pair demands share searches to narrow the gap after
Corollary 8.7? Other open questions include removing the square-root
logarithmic gap for balanced matching, reducing peak storage,
implementing the decision trees efficiently and finding one workflow
plan when preserving all patterns is expensive.

\par

%% file: front/acknowledgments.tex
\subsection{Acknowledgments}\label{acknowledgments}

ChatGPT (OpenAI) was used as an interactive research and writing
assistant during the development of the ideas and preparation of this
manuscript, including exploration of formulations, organization and
checking of proof structures, assistance with literature-search queries,
and language editing. All mathematical claims and citations remain the
responsibility of those submitting this work.

\par

%% file: appendices/A-packing.tex
\subsection{\texorpdfstring{Appendix A. Detailed Proof of the
Role-Demand \(H\)-Packing
Theorem}{Appendix A. Detailed Proof of the Role-Demand H-Packing Theorem}}\label{app:h-packing-details}

This appendix supplies the details omitted from
\hyperref[thm:h-packing]{Theorem 8.8}. Retain the notation of
\hyperref[sec:h-packing]{Section 8.3}: \(H\) is fixed and contains an
edge, \(X\) is a supplied vertex cover of size \(\ell\),
\(U=V(G)\setminus X\), and a non-isolated role demand is a pair
\((\rho,N_\rho)\) with \(|N_\rho|=\deg_H(\rho)\).

\phantomsection\label{lem:h-role-once}{} \textbf{Lemma A.1} (Uniqueness
of non-isolated role demands). Across a vertex-disjoint \(H\)-packing, a
fixed non-isolated demand \((\rho,N_\rho)\) is required at most once.

\emph{Proof.} Because \(\rho\) is non-isolated,
\(N_\rho\neq\varnothing\). If two different copies used the same demand
\((\rho,N_\rho)\), then every vertex of \(N_\rho\) would belong to both
copies, contradicting vertex-disjointness. Within one copy the pattern
role \(\rho\) occurs only once. \(\square\)

\phantomsection\label{lem:h-cover-use}{} \textbf{Lemma A.2} (Cover use
by each copy). Every copy of \(H\) in \(G\) uses at least \(\tau(H)\)
vertices of \(X\).

\emph{Proof.} The vertices of a copy mapped into \(U\) form an
independent set because \(U\) is independent. Hence the vertices of the
copy mapped into \(X\) meet every edge of the copy. Pulling them back
through the copy isomorphism gives a vertex cover of \(H\), whose size
is at least \(\tau(H)\). \(\square\)

Thus at most \(K=\lfloor\ell/\tau(H)\rfloor\) copies use at most
\(m_H=hK\) outside vertices. The \(h_0K\) labelled isolated roles and
\(\sum_{\rho:\deg_H(\rho)>0}\binom{\ell}{\deg_H(\rho)}\) other demands
total \(O_H(\ell^\Delta)\) for \(\ell\ge1\).

\textbf{Proof of \hyperref[thm:h-packing]{Theorem 8.8}.} After the
preliminary tests, \(1\le p\le K\). Computing and uncomputing one role
predicate costs at most \(2|N_\rho|\le2\Delta\) queries. Isolated roles
require none. Apply Theorem 4.7 with \(m=\min\{m_H,n\}\), \(b=n\) padded
positions and \(a=O_H(\ell^\Delta)\) demands. This costs
\(O_H(\ell^{\Delta+1/2}\sqrt n)\) queries. Corollary 4.10 keeps at most
\(a\) outside labels and \(am\) incidences without additional queries.
Retain the labels for isolated roles even though they certify no edges.

Take any vertex-disjoint \(H\)-packing \(\mathcal P\) in \(G\) and keep
every pattern vertex whose image lies in \(X\) fixed. For each
non-isolated role whose image lies in \(U\), create the corresponding
demand \((\rho,N_\rho)\). By Lemma A.1 these non-isolated demands are
distinct across the packing. For each isolated role whose image lies in
\(U\), use a distinct labelled copy of \((\rho,\varnothing)\). The
complete demand set has size at most \(m_H\) and is injectively realized
by the original outside vertices.

Since the assignment is injective it also uses at most \(n\) candidates,
so the cap suffices. Thus Corollary 4.10 supplies an injective
realization entirely in \(E^\star\). The template fixes the copy
membership of every role and all images in \(X\). Every required edge
either lies in the retained core graph or joins a filled outside slot to
a core neighbor specified by its demand. No required edge can join two
outside slots because \(U\) is independent. An isolated outside slot
needs only its distinct label. A single injection across all copies
preserves vertex-disjointness and the number of copies. Conversely, the
same copies remain valid in \(G\) because additional edges are allowed.
This verifies the certified replacement and lifting conditions of
Definition 4.2 for the restricted relation.

Read \(G[X]\) in \(O(\ell^2)\) queries and search the certified graph
classically. Taking the cheaper of this algorithm and the complete read
proves the result. \(\square\)

\par

%% file: appendices/B-workflows.tex
\subsection{Appendix B. The cost of preserving workflow
patterns}\label{app:workflow}

\phantomsection\label{prop:workflow-summary}{} \textbf{Proposition B.1}
(A tight family for summaries). Let \(h=2r\ge4\) and \(b\ge2h\). Allow
exactly the patterns with one block of size \(r\) and all remaining
blocks singletons. With \(a=\binom{h}{r}+h\), producing a summary in the
sense of \hyperref[thm:workflow]{Theorem 9.1} costs
\(\Theta(h\sqrt{b\min\{a,b\}})\) authorization-bit queries. This bound
concerns simultaneous recovery of pattern feasibility. It does not give
the same lower bound for finding one plan.

\emph{Proof.} The upper bound is Theorem 9.1. Give each task a dedicated
user authorized only for it. Each of the remaining \(N_U=b-h\) users is
authorized for either \(r-1\) or \(r\) tasks. A pattern with large block
\(B\) is feasible exactly when some variable user has authorization set
\(B\). Indeed, the dedicated users cover the remaining singletons. Thus
a correct summary reveals which size-\(r\) sets occur. All answers must
follow from the same output, so counting feasible patterns incurs no
additional error or queries.

Write \(D_0=\binom{h}{r}\) and \(D_1=\binom{h}{r-1}\). Let \(X_j\)
contain inputs with exactly \(j\) variable columns of size \(r\), all
distinct. The others have size \(r-1\) and may repeat. We have \[
|X_j|=\binom{N_U}{j} (D_0)_j D_1^{N_U-j},
\] where \((D_0)_j\) counts ordered choices of \(j\) distinct sets. Put
\(p=\lfloor\min\{N_U,D_0\}/2\rfloor\). A correct summary distinguishes
\(X_p\) from \(X_{p+1}\) by counting feasible patterns.

Join two inputs in opposite layers when they differ in one bit. Each
upper input has \((p+1)r\) lower neighbors, obtained by removing one
authorization from a size-\(r\) column. Lower degrees can vary. To
account for this, let \(F\) be the rectangular zero-one matrix of this
relation. The symmetric adversary matrix has off-diagonal blocks
\(F,F^{\mathsf T}\) and zero diagonal blocks. Each coordinate filter
keeps only pairs differing at that bit, a partial matching of norm at
most one. By the general adversary bound \QRKcite[Definition 3.3 and
Theorem 1.1]{29}, the query lower bound is \(\Omega(\|F\|)\). Evaluating
on normalized all-ones vectors gives \[
\begin{aligned}
\|F\|^2
&\ge ((p+1)r)^2\frac{|X_{p+1}|}{|X_p|}\\
&=(N_U-p)(p+1)r^2\frac{D_0-p}{D_1}.
\end{aligned}
\] Here \(N_U-p\ge N_U/2\), \(D_0-p\ge D_0/2\), \(D_1\le D_0\) and
\(p+1\ge\min\{N_U,D_0\}/2\). Since \(N_U\ge b/2\) and \(D_0\ge h\), we
have \(D_0\ge a/2\) and hence \(\min\{N_U,D_0\}\ge\min\{b,a\}/2\).
Substitution with \(r=h/2\) gives the claimed order. \(\square\)

On the same restricted inputs, one plan can be found by searching for a
single size-\(r\) column using \(O(h\sqrt b)\) bit queries \QRKcite{15}.
That search reveals no list of the other feasible patterns. The lower
bound applies even to a summary that supports only simultaneous
decisions, provided all answers are recoverable from the same correct
classical output.

\par

%% file: appendices/C-background.tex
\subsection{Appendix C. Background for
non-specialists}\label{app:background}

\textbf{Maximal versus maximum.} On the path \(a-b-c-d\), the single
edge \(bc\) is maximal. Both remaining edges touch it. Replacing \(bc\)
by \(ab\) and \(cd\) gives a maximum matching of size two. In Section 6
we can use a maximal matching to find a small core, but choosing
representatives by Theorem 5.13 requires a maximum matching.

\textbf{How to enlarge a matching.} On the same path, the edges
\(ab,bc,cd\) are successively outside, inside and outside the original
matching. A path along which membership alternates is an
\emph{alternating path}. If it joins two distinct unmatched vertices and
begins and ends with edges outside the matching, it is an
\emph{augmenting path}. Exchanging the chosen and unchosen edges along
it adds exactly one edge to the matching. Conversely, if a larger
matching exists, compare the two matchings after deleting their common
edges. The remaining edges form alternating paths and even cycles. Some
path must have more edges from the larger matching. It gives an
augmentation of the smaller one.

\textbf{Hall's theorem.} Think of the left vertices as demands and the
right vertices as candidates. Three demands sharing just two candidates
leave at least one demand unserved. Hall's theorem \QRKcite{17} says this is
the only kind of obstruction. The largest shortfall \(|T|-|N_B(T)|\)
over subsets \(T\subseteq S\) counts exactly how many demands in \(S\)
must go unserved. The empty subset ensures that this maximum is
nonnegative.

A vertex cover meets every edge. An edge between two vertices outside it
would be uncovered, so the outside set is independent.

\textbf{Kőnig's theorem.} A cover must pay for every edge of a matching
with a different vertex. Thus \(\nu(G)\le\tau(G)\) for any graph. For
bipartite graphs Kőnig's theorem \QRKcite{17} gives equality. On the
four-vertex path above, the matching \(\{ab,cd\}\) and the cover
\(\{b,c\}\) both have size two. Each certifies that the other is
optimal. Lemma 5.2 uses the same reasoning when only some edges are
known.

\textbf{From a cover to a linear program.} Give vertex \(v\) a variable
\(x_v\) equal to one if chosen and zero otherwise. Each edge \(uv\)
requires \(x_u+x_v\ge1\). To obtain a \emph{fractional cover}, allow any
\(0\le x_v\le1\). Minimizing \(\sum_v x_v\) under these linear
inequalities is a linear program. The allowed points form a bounded
region called a \emph{polytope}. A polytope is \emph{integral} if all
its corners have integer coordinates. Points between corners can still
be fractional.

For the bipartite cover problem the equality of the fractional and
integer minima follows directly from Kőnig's theorem. Sum the edge
inequalities over a maximum matching. No variable is counted twice, so
every fractional cover has total weight at least \(\nu(B)\). An ordinary
cover of size \(\nu(B)\) attains the bound. This argument will let us
use fractional points to reason about integer answers.

\textbf{Cutting planes and centroids.} Imagine learning the edge
inequalities one at a time. Each new inequality keeps the points on one
side of a plane and removes the others. This is a \emph{cut}. The
\emph{centroid} is the average position of a point drawn uniformly from
the current region, or its center of mass. A cut that excludes the
centroid removes a constant fraction of the volume \QRKcite{16}. Lemma 5.1
explains how small the volume can become before we know that no feasible
point remains.

\textbf{From classical queries to quantum queries.} A deterministic
decision tree asks for one input bit at each internal node. Its two
children describe what to do after answers zero and one. The answers
select a path to a leaf, which records the information needed to produce
the output. For example, a scan for the first edge can predict zero at
every query. Even a long scan makes at most one wrong prediction because
it ends at the first hit.

\par

%% file: appendices/D-alternatives.tex
\subsection{Appendix D. Alternative derivations}\label{app:alternatives}

\subsubsection{D.1 Adversary proof of Lemma
5.4}\label{d.1-adversary-proof-of-lemma-5.4}

Use the reciprocal costs and path bound \(\Lambda\) of Lemma 5.4. The
key is that two paths to different leaves diverge at exactly one shared
node.

Let \(f(x)\) denote the leaf reached on input \(x\). Keep distinct
leaves separate even when they produce the same final answer. Give each
internal node \(v\) a distinct orthonormal vector \(e_v\) and let
\(j(v)\) be the index queried there. For each input bit \(j\), collect
all visits that query it in one vector \[
u_{xj}=\sum_{v\text{ visited on }x:\,j(v)=j}
\sqrt{c_{v,x_j}}\,e_v.
\] Orthogonality makes \(\sum_j\|u_{xj}\|^2\) equal to the path cost,
hence at most \(\Lambda\). It also means that only visits to the same
node contribute to an inner product. Consider two inputs \(x,y\) and sum
only over bits on which they differ. Their common path before the first
disagreement contributes nothing. At the first disagreement the
contribution is \(\sqrt{c_{v,0}c_{v,1}}=1\). Afterward the paths lie in
disjoint subtrees. If the leaves coincide, there is no disagreement on
the path. Thus \[
\sum_{j:x_j\ne y_j}\langle u_{xj},u_{yj}\rangle
=\mathbf 1[f(x)\ne f(y)].
\] These vectors give a \emph{filtered norm factorization} \QRKcite[Definition 3.1]{29}. The filter in this formula keeps only indices for
which \(x_j\ne y_j\). Theorems 3.4 and 1.1 of \QRKcite{29} turn the
squared-norm bound into the same \(O(\Lambda)\) quantum query bound for
any finite set of leaves.

\subsubsection{D.2 Vertex Cover via general
matching}\label{d.2-vertex-cover-via-general-matching}

\textbf{Alternative derivation using general maximum matching.} Apply
\QRKcite[Theorem 1.9]{19} with our lifting argument. The threshold
subroutine in \QRKcite[Algorithm 6, line 13]{19} prints a negative decision
on exhaustion. As \QRKcite[Section 5.2]{19} explains, the current matching
is then maximum on a successful run. Retain it for its endpoints.

For \(1\le k\le n-3\), apply \QRKcite[Lemma 3.1]{19} with argument \(k\).
Reject malformed outputs as in Remark 5.10. More than \(k\) matching
edges certify \textbf{NO}. Otherwise their endpoints give a core of size
at most \(2k\). Add a known disjoint edge to the cross graph to ensure a
positive matching number for \QRKcite[Theorem 1.9]{19}, giving
\(1\le \mu=\nu(B_\times)+1\le2k+1\). Route non-cross queries to a
diagonal zero and apply the known bit locally. Each oracle call costs at
most one graph query.

Run two independent maximum-matching trials, each capped at the
worst-case budget for \(\mu\le2k+1\), namely \(O(n\sqrt k+k^2)\). Before
querying edges discard malformed lists, including those with more than
\(2k+1\) edges, a missing added edge or invalid cross pairs. Every
maximum matching contains the added edge. Keep the largest verified
matching, returning \textbf{NO} if neither passes. Remove the added edge
and reject if more than \(k\) edges remain. Read the residual graph on
at most \(3k\) vertices and use the tie-breaking rule of Lemma 7.5.
Return that cover if it has size at most \(k\), and \textbf{NO}
otherwise. The initial failure probability is at most \(1/6\) by \QRKcite[Lemma 3.1]{19}. Conditional on initial success, one successful trial
suffices because no verified matching is larger than a maximum one. The
total error is at most \(1/6+(1/3)^2=5/18<1/3\). Lemma 5.5 additionally
gives a rectangular bound and the selected columns.

\par

%% file: references.tex
\subsection{References}\label{references}

\interlinepenalty=10000

\QRKentry{1} T. Terao and R. Mori, ``Parameterized quantum query algorithms
for graph problems,'' in \emph{32nd Annual European Symposium on
Algorithms (ESA 2024)}, Leibniz International Proceedings in Informatics
(LIPIcs), vol.~308, 2024, pp.~99:1--99:16. doi:
\href{https://doi.org/10.4230/LIPIcs.ESA.2024.99}{10.4230/LIPIcs.ESA.2024.99}.

\QRKentry{2} N. S. Mendelsohn and A. L. Dulmage, ``Some generalizations of
the problem of distinct representatives,'' \emph{Canadian Journal of
Mathematics}, vol.~10, pp.~230--241, 1958. doi:
\href{https://doi.org/10.4153/CJM-1958-027-8}{10.4153/CJM-1958-027-8}.

\QRKentry{3} J. Blikstad, J. van den Brand, Y. Efron, S. Mukhopadhyay, and D.
Nanongkai, ``Nearly optimal communication and query complexity of
bipartite matching,'' in \emph{63rd IEEE Annual Symposium on Foundations
of Computer Science (FOCS)}, 2022, pp.~1174--1185. doi:
\href{https://doi.org/10.1109/FOCS54457.2022.00113}{10.1109/FOCS54457.2022.00113}.
FOCS proceedings version; full version: arXiv:2208.02526.

\QRKentry{4} H. Dell and D. van Melkebeek, ``Satisfiability allows no
nontrivial sparsification unless the polynomial-time hierarchy
collapses,'' \emph{Journal of the ACM}, vol.~61, no. 4, Art. 23,
pp.~23:1--23:27, 2014. doi:
\href{https://doi.org/10.1145/2629620}{10.1145/2629620}.

\QRKentry{5} S. Kimmel and R. T. Witter, ``A query-efficient quantum
algorithm for maximum matching on general graphs,'' in \emph{17th
International Symposium on Algorithms and Data Structures (WADS 2021)},
Lecture Notes in Computer Science, vol.~12808, 2021, pp.~543--555. doi:
\href{https://doi.org/10.1007/978-3-030-83508-8_39}{10.1007/978-3-030-83508-8\_39}.

\QRKentry{6} S. Kundu and E. L. Lawler, ``A matroid generalization of a
theorem of Mendelsohn and Dulmage,'' \emph{Discrete Mathematics},
vol.~4, no. 2, pp.~159--163, 1973. doi:
\href{https://doi.org/10.1016/0012-365X(73)90078-2}{10.1016/0012-365X(73)90078-2}.

\QRKentry{7} H. L. Bodlaender, B. M. P. Jansen, and S. Kratsch, ``Kernel
bounds for path and cycle problems,'' \emph{Theoretical Computer
Science}, vol.~511, pp.~117--136, 2013. doi:
\href{https://doi.org/10.1016/j.tcs.2012.09.006}{10.1016/j.tcs.2012.09.006}.
Numbered results cited here follow
\href{https://arxiv.org/abs/1106.4141v2}{arXiv:1106.4141v2}.

\QRKentry{8} F. V. Fomin, B. M. P. Jansen, and M. Pilipczuk, ``Preprocessing
subgraph and minor problems: When does a small vertex cover help?''
\emph{Journal of Computer and System Sciences}, vol.~80, no. 2,
pp.~468--495, 2014. doi:
\href{https://doi.org/10.1016/j.jcss.2013.09.004}{10.1016/j.jcss.2013.09.004}.

\QRKentry{9} T. Koana and S. Kumabe, ``Kernelization for \(H\)-Packing
Revisited,'' in \emph{34th Annual European Symposium on Algorithms (ESA
2026)}, Leibniz International Proceedings in Informatics (LIPIcs),
vol.~388, 2026, pp.~87:1--87:15. doi:
\href{https://doi.org/10.4230/LIPIcs.ESA.2026.87}{10.4230/LIPIcs.ESA.2026.87}.
Full version \href{https://arxiv.org/abs/2607.14779}{arXiv:2607.14779}.

\QRKentry{10} L. K. Grover, ``A fast quantum mechanical algorithm for
database search,'' in \emph{Proceedings of the 28th Annual ACM Symposium
on Theory of Computing (STOC)}, 1996, pp.~212--219. doi:
\href{https://doi.org/10.1145/237814.237866}{10.1145/237814.237866}.

\QRKentry{11} C. H. Bennett, E. Bernstein, G. Brassard, and U. Vazirani,
``Strengths and weaknesses of quantum computing,'' \emph{SIAM Journal on
Computing}, vol.~26, no. 5, pp.~1510--1523, 1997. doi:
\href{https://doi.org/10.1137/S0097539796300933}{10.1137/S0097539796300933}.

\QRKentry{12} C. Y.-Y. Lin and H.-H. Lin, ``Upper bounds on quantum query
complexity inspired by the Elitzur--Vaidman bomb tester,'' \emph{Theory
of Computing}, vol.~12, no. 18, pp.~1--35, 2016. doi:
\href{https://doi.org/10.4086/toc.2016.v012a018}{10.4086/toc.2016.v012a018}.
Section numbering here follows
\href{https://arxiv.org/abs/1410.0932v2}{arXiv:1410.0932v2}.

\QRKentry{13} J. E. Hopcroft and R. M. Karp, ``An \(n^{5/2}\) algorithm for
maximum matchings in bipartite graphs,'' \emph{SIAM Journal on
Computing}, vol.~2, no. 4, pp.~225--231, 1973. doi:
\href{https://doi.org/10.1137/0202019}{10.1137/0202019}.

\QRKentry{14} H. Buhrman, R. Cleve, R. de Wolf, and C. Zalka, ``Bounds for
small-error and zero-error quantum algorithms,'' in \emph{40th Annual
Symposium on Foundations of Computer Science (FOCS)}, 1999,
pp.~358--368. doi:
\href{https://doi.org/10.1109/SFFCS.1999.814607}{10.1109/SFFCS.1999.814607}.

\QRKentry{15} M. Boyer, G. Brassard, P. Høyer, and A. Tapp, ``Tight bounds on
quantum searching,'' \emph{Fortschritte der Physik}, vol.~46, nos. 4--5,
pp.~493--505, 1998. doi:
\href{https://doi.org/10.1002/\%28SICI\%291521-3978\%28199806\%2946\%3A4\%2F5\%3C493\%3A\%3AAID-PROP493\%3E3.0.CO\%3B2-P}{10.1002/(SICI)1521-3978(199806)46:4/5\textless493::AID-PROP493\textgreater3.0.CO;2-P}.

\QRKentry{16} B. Grünbaum, ``Partitions of mass-distributions and of convex
bodies by hyperplanes,'' \emph{Pacific Journal of Mathematics}, vol.~10,
no. 4, pp.~1257--1261, 1960. doi:
\href{https://doi.org/10.2140/pjm.1960.10.1257}{10.2140/pjm.1960.10.1257}.

\QRKentry{17} L. Lovász and M. D. Plummer, \emph{Matching Theory},
North-Holland Mathematics Studies, vol.~121, Amsterdam: North-Holland,
1986.

\QRKentry{18} S. Beigi and L. Taghavi, ``Quantum Speedup Based on Classical
Decision Trees,'' \emph{Quantum}, vol.~4, p.~241, 2020. doi:
\href{https://doi.org/10.22331/q-2020-03-02-241}{10.22331/q-2020-03-02-241}.

\QRKentry{19} T. Terao and R. Mori, ``Parameterized quantum query algorithms
for graph problems,'' full version,
\href{https://arxiv.org/abs/2408.03864v1}{arXiv:2408.03864v1}, 2024.
doi:
\href{https://doi.org/10.48550/arXiv.2408.03864}{10.48550/arXiv.2408.03864}.

\QRKentry{20} S. Beigi, L. Taghavi, and A. Tajdini, ``Time- and Query-optimal
Quantum Algorithms Based on Decision Trees,'' \emph{ACM Transactions on
Quantum Computing}, vol.~3, no. 4, pp.~1--31, 2022. doi:
\href{https://doi.org/10.1145/3519269}{10.1145/3519269}.

\QRKentry{21} J. E. Bonin, \emph{An Introduction to Transversal Matroids},
expository notes, 27 pp., 2010.
\href{https://bpb-us-e1.wpmucdn.com/blogs.gwu.edu/dist/3/152/files/2016/04/TransversalNotes-2ltphpb.pdf}{Author's
notes}.

\QRKentry{22} D. Marx, ``A parameterized view on matroid optimization
problems,'' \emph{Theoretical Computer Science}, vol.~410, no. 44,
pp.~4471--4479, 2009. doi:
\href{https://doi.org/10.1016/j.tcs.2009.07.027}{10.1016/j.tcs.2009.07.027}.

\QRKentry{23} F. V. Fomin, D. Lokshtanov, F. Panolan, and S. Saurabh,
``Efficient Computation of Representative Families with Applications in
Parameterized and Exact Algorithms,'' \emph{Journal of the ACM},
vol.~63, no. 4, Art. 29, pp.~29:1--29:60, 2016. doi:
\href{https://doi.org/10.1145/2886094}{10.1145/2886094}.

\QRKentry{24} S. Kratsch and M. Wahlström, ``Representative Sets and
Irrelevant Vertices: New Tools for Kernelization,'' \emph{Journal of the
ACM}, vol.~67, no. 3, Art. 16, pp.~16:1--16:50, 2020. doi:
\href{https://doi.org/10.1145/3390887}{10.1145/3390887}.

\QRKentry{25} W. van Dam, ``Quantum Oracle Interrogation: Getting All
Information for Almost Half the Price,'' in \emph{39th Annual Symposium
on Foundations of Computer Science (FOCS)}, 1998, pp.~362--367. doi:
\href{https://doi.org/10.1109/SFCS.1998.743486}{10.1109/SFCS.1998.743486}.

\QRKentry{26} E. Farhi, J. Goldstone, S. Gutmann, and M. Sipser, ``Limit on
the Speed of Quantum Computation in Determining Parity,'' \emph{Physical
Review Letters}, vol.~81, no. 24, pp.~5442--5444, 1998. doi:
\href{https://doi.org/10.1103/PhysRevLett.81.5442}{10.1103/PhysRevLett.81.5442}.

\QRKentry{27} F. N. Abu-Khzam, R. L. Collins, M. R. Fellows, M. A. Langston,
W. H. Suters, and C. T. Symons, ``Kernelization Algorithms for the
Vertex Cover Problem: Theory and Experiments,'' in \emph{Proceedings of
the Sixth Workshop on Algorithm Engineering and Experiments and the
First Workshop on Analytic Algorithmics and Combinatorics}, SIAM, 2004,
pp.~62--69.
\href{https://www1.cs.columbia.edu/~rlc2119/papers/ACFLSS.pdf}{Authors'
extended abstract}.

\QRKentry{28} A. Cornelissen, N. S. Mande, and S. Patro, ``Improved Quantum
Query Upper Bounds Based on Classical Decision Trees,'' \emph{Quantum},
vol.~9, Art. 1777, 2025. doi:
\href{https://doi.org/10.22331/q-2025-06-23-1777}{10.22331/q-2025-06-23-1777}.
\href{https://arxiv.org/pdf/2203.02968v3}{Accepted text}.

\QRKentry{29} T. Lee, R. Mittal, B. W. Reichardt, R. Špalek, and M. Szegedy,
``Quantum Query Complexity of State Conversion,'' in \emph{52nd Annual
IEEE Symposium on Foundations of Computer Science (FOCS)}, 2011,
pp.~344--353. doi:
\href{https://doi.org/10.1109/FOCS.2011.75}{10.1109/FOCS.2011.75}.
Numbering follows
\href{https://arxiv.org/abs/1011.3020v2}{arXiv:1011.3020v2}.

\QRKentry{30} S. Senge, ``LAIF: Autoresearch for the Rest of Us. A Framework
for Open Computational Problems, with its Results of October and
November 2026,'' preprint,
\href{https://arxiv.org/abs/2612.01141}{arXiv:2612.01141}, 2026.
Accompanying results at revision 4451898,
\href{https://github.com/ssenge/LAIF/tree/4451898bc46cd214bbf74bf941f8522f539b6590/laif/vertex-cover-lp-kernel-queries}{Vertex
Cover} and
\href{https://github.com/ssenge/LAIF/blob/4451898bc46cd214bbf74bf941f8522f539b6590/laif/quantum-assignment-queries/README.md}{bounded-cost
assignment}.

\QRKentry{31} G. L. Nemhauser and L. E. Trotter, Jr., ``Vertex packings:
Structural properties and algorithms,'' \emph{Mathematical Programming},
vol.~8, pp.~232--248, 1975. doi:
\href{https://doi.org/10.1007/BF01580444}{10.1007/BF01580444}.

\QRKentry{32} Y. Cheng, T. Jiang, P. Sawettamalya, and H. Yu, ``On the
Communication Complexity of Maximum Matching and Negative-Weight
Shortest Paths,'' preprint,
\href{https://arxiv.org/abs/2607.05751v1}{arXiv:2607.05751v1}, 2026.

\QRKentry{33} A. Ambainis, ``Quantum lower bounds by quantum arguments,''
\emph{Journal of Computer and System Sciences}, vol.~64, no. 4,
pp.~750--767, 2002. doi:
\href{https://doi.org/10.1006/jcss.2002.1826}{10.1006/jcss.2002.1826}.
Numbering follows
\href{https://arxiv.org/abs/quant-ph/0002066}{arXiv:quant-ph/0002066},
2000.

\QRKentry{34} S. Zhang, ``On the power of Ambainis lower bounds,''
\emph{Theoretical Computer Science}, vol.~339, pp.~241--256, 2005. doi:
\href{https://doi.org/10.1016/j.tcs.2005.01.019}{10.1016/j.tcs.2005.01.019}.
Numbering follows
\href{https://arxiv.org/abs/quant-ph/0311060v2}{arXiv:quant-ph/0311060v2},
2004.

\QRKentry{35} M. Chlebík and J. Chlebíková, ``Crown reductions for the
minimum weighted vertex cover problem,'' \emph{Discrete Applied
Mathematics}, vol.~156, no. 3, pp.~292--312, 2008. doi:
\href{https://doi.org/10.1016/j.dam.2007.03.026}{10.1016/j.dam.2007.03.026}.
Earlier version \href{https://eccc.weizmann.ac.il/report/2004/101/}{ECCC
TR04-101}, 2004.

\QRKentry{36} D. Karapetyan, A. J. Parkes, G. Z. Gutin, and A. Gagarin,
``Pattern-Based Approach to the Workflow Satisfiability Problem with
User-Independent Constraints,'' \emph{Journal of Artificial Intelligence
Research}, vol.~66, pp.~85--122, 2019. doi:
\href{https://doi.org/10.1613/jair.1.11339}{10.1613/jair.1.11339}.

\QRKentry{37} G. Gutin, S. Kratsch, and M. Wahlström, ``Polynomial Kernels
and User Reductions for the Workflow Satisfiability Problem,''
\emph{Algorithmica}, vol.~75, no. 2, pp.~383--402, 2016. Full version
\href{https://arxiv.org/abs/1409.7261}{arXiv:1409.7261}.

\QRKentry{38} R. Beals, H. Buhrman, R. Cleve, M. Mosca, and R. de Wolf,
``Quantum lower bounds by polynomials,'' \emph{Journal of the ACM},
vol.~48, no. 4, pp.~778--797, 2001. doi:
\href{https://doi.org/10.1145/502090.502097}{10.1145/502090.502097}.

\QRKentry{39} J. Oxley, \emph{Matroid Theory}, 2nd ed., Oxford University
Press, 2011.
\href{https://doi.org/10.1093/acprof:oso/9780198566946.001.0001}{Publisher
DOI}.

\QRKentry{40} A. Ambainis and R. Špalek, ``Quantum algorithms for matching
and network flows,'' in \emph{STACS 2006}, 2006, pp.~172--183. doi:
\href{https://doi.org/10.1007/11672142_13}{10.1007/11672142\_13}.

\QRKentry{41} S. Dörn, ``Quantum algorithms for matching problems,''
\emph{Theory of Computing Systems}, vol.~45, no. 3, pp.~613--628, 2009.
doi:
\href{https://doi.org/10.1007/s00224-008-9118-x}{10.1007/s00224-008-9118-x}.

\QRKentry{42} J. Chen, I. A. Kanj, and W. Jia, ``Vertex cover: Further
observations and further improvements,'' \emph{Journal of Algorithms},
vol.~41, no. 2, pp.~280--301, 2001. doi:
\href{https://doi.org/10.1006/jagm.2001.1186}{10.1006/jagm.2001.1186}.

\QRKentry{43} T. Lee, F. Magniez, and M. Santha, ``Learning graph based
quantum query algorithms for finding constant-size subgraphs,''
\emph{Chicago Journal of Theoretical Computer Science}, vol.~2012,
\href{https://cjtcs.cs.uchicago.edu/articles/2012/10/contents.html}{Article
10}, 2012. Preprint
\href{https://arxiv.org/abs/1109.5135}{arXiv:1109.5135}.

\QRKentry{44} D. Cohen, J. Crampton, A. Gagarin, G. Gutin, and M. Jones,
``Iterative Plan Construction for the Workflow Satisfiability Problem,''
\emph{Journal of Artificial Intelligence Research}, vol.~51,
pp.~555--577, 2014. doi:
\href{https://doi.org/10.1613/jair.4435}{10.1613/jair.4435}.

\QRKentry{45} F. Le Gall, ``Improved Quantum Algorithm for Triangle Finding
via Combinatorial Arguments,'' in \emph{55th Annual IEEE Symposium on
Foundations of Computer Science (FOCS)}, pp.~216--225, 2014. doi:
\href{https://doi.org/10.1109/FOCS.2014.31}{10.1109/FOCS.2014.31}. Full
version \href{https://arxiv.org/abs/1407.0085}{arXiv:1407.0085}, Theorem
1.1.

\par